\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,mathtools,microtype,booktabs}
\usepackage[a4paper,left=28mm,right=28mm,top=27mm,bottom=28mm,headheight=14pt]{geometry}
\usepackage[dvipsnames]{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning}
\definecolor{citeblue}{RGB}{0,62,168}
\definecolor{linkred}{RGB}{168,24,36}
\definecolor{urlgreen}{RGB}{0,104,74}
\usepackage[colorlinks=true,citecolor=citeblue,linkcolor=linkred,urlcolor=urlgreen,bookmarksnumbered=true,pdflang={en}]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{introtheorem}{Theorem}

\providecommand{\paragraph}[1]{\par\smallskip\noindent\textbf{#1}\enspace}

\allowdisplaybreaks[1]
\tikzset{base/.style={rectangle,rounded corners=2pt,draw=black!70,align=center,minimum height=12mm,text width=40mm,inner sep=2pt,font=\footnotesize},
ext/.style={base,dashed,draw=citeblue,fill=citeblue!3},
main/.style={base,fill=black!7,line width=0.9pt},
arr/.style={-{Stealth[length=1.6mm]},semithick,draw=black!75}}
\newcommand{\F}{\mathbb F}
\newcommand{\PP}{\mathbb P}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\zz}{\mathbb Z}
\title[Reciprocity and an elliptic factor]{Reciprocal hyperplane periods and the elliptic factor of a double octic}
\author{Santiago Pineda Montoya}
\address{Independent researcher, Colombia}
\email{sapinedamoscience@gmail.com}
\author{Vedran Men\dj{}u\v{s}i\'c}
\address{Independent researcher, Croatia}
\date{28 December 2026. Research manuscript (R10)}
\begin{document}
\begin{abstract}
A condition on three pairs of lines defining a conic locus extends
to any number of pencils. We compute the Hodge polynomials of the
two reciprocal eigenspaces and show how the first normal derivative
generates the smaller one. For four pairs their ranks are ten and
two. We identify the second piece with an elliptic variation up to
Tate twist. A character-sum proof gives its Frobenius factor using
a quartic with four explicit branch points. For any number of pairs
two cyclic convolutions give every coefficient of both reciprocal
Frobenius factors. A finite conic transform gives the smaller
twisted trace modulo the field size directly from any trivalent
path, also for nonsplit reciprocal pairs. We give two complete
rank-seven examples. We give the exact zeta function of a residual
intersection, recover all slopes by additional Legendre modes, and
exhibit two tuples indistinguishable by the original block congruences.
The six-row intersection has 64 split ordinary double points
and admits a projective crepant small resolution. For seven rows
we construct a crepant resolution with sixteen surface fibres
and determine all its Frobenius polynomials. More generally
we resolve the projective residual model in every length
with smooth torus intersection. A reduction on boundary
words computes all geometric fibre dimensions. The resolutions
are semismall exactly through nine rows. A generating series
separates the universal contribution to Frobenius from the
reciprocal factor for the normalized family.
\end{abstract}
\maketitle
\tableofcontents
\section{Introduction}
The coefficientwise product of four Legendre generating functions
has a distinguished transverse derivative. On the reciprocal locus
its coefficients acquire the factor $k+1/2$. The resulting real
series is closely connected with a classical elliptic integral.
The evaluation of the sum with weights $2k+1$ was already given
by Baranov \cite{Bar}. Our questions concern the full system of
periods in which this integral occurs, its complement and the
arithmetic of the corresponding rank-two factor.

For four rows $(a,a^{-1}),(b,b^{-1}),(c,c^{-1}),(d_0,d_0^{-1})$
write $\tau x=x+x^{-1}$. Away from collisions the elliptic curve is
\[
 k^2=(v-\tau(ab))(v-\tau(a/b))(v-\tau(cd_0))(v-\tau(c/d_0)).
\]
We obtain it first by a calculation over finite fields using both
the split torus and the torus of norm one. We then compare the
rational and $\ell$-adic systems. The result is an identification
of realizations. We do not construct a cycle inducing it on Chow motives.

Section~\ref{fullrecovery} gives three further inputs for complete
recovery. The projective residual count and the corrected affine
tree differ by a universal polynomial. A finite collection of
angular projections computes the traces, and a univariate calculation
works even without normalizing the rows. The original scalar block
residues alone cannot distinguish all middle-slope eigenvalues. For six rows
we also describe a resolution whose full third cohomology realizes
the required characteristic polynomial. Section~\ref{sevenres9}
counts Jacobian ranks at every length and resolves the
fourfold in length seven by ordered blowups of divisors.
Section~\ref{ambient10} gives a uniform proof by dividing
all matrix entries simultaneously. The same calculation turns
the exceptional plane into a recursion on the supports of
consecutive blocks. Smallness has two meanings here. The map
has no exceptional divisors for any length. The strict fibre
inequality of intersection cohomology holds only through six rows.

\section{Setup and dependencies}\label{setup}
\begin{center}
\begin{tikzpicture}
\node[ext] (c) at (-4.9,0) {Conic equation\\\cite{Tower}};
\node[ext] (h) at (0,0) {Hodge calculation\\and generation \cite{Cyc}};
\node[ext] (t) at (4.9,0) {Toric boundary\\\cite{Count}};
\node[main] (s) at (-4.9,-2) {Involution and\\Hodge splitting};
\node[main] (l) at (0,-2) {Legendre equation\\and normal derivative};
\node[main] (n) at (4.9,-2) {Norm sums and\\quartic curve};
\node[base] (b) at (-4.9,-4) {Ranks ten and two\\for four pairs};
\node[main] (e) at (0,-4) {Elliptic variation\\up to Tate twist};
\node[ext] (a) at (4.9,-4) {Density and\\fixed part};
\foreach \u/\v in {c/s,h/s,h/l,t/n,s/b,l/b,n/e,b/e,a/e} \draw[arr] (\u)--(\v);
\end{tikzpicture}
\end{center}
Dashed boxes are inputs. For $d\ge2$ choose nonzero slopes
$a_i,b_i$ with $a_i\ne b_i$ and $\prod s_i\ne1$ for every selection
$s_i\in\{a_i,b_i\}$. In $(\PP^1)^d$ take the closure of
$\prod_i z_i=1$. Use the toric resolution $X_d$ obtained by subdividing
each orthant in the sum-zero hyperplane into cones with rays $e_i-e_j$
indexed by chains in the coordinatewise order on pairs of positive and
negative positions. Write $\widetilde X_d$ for the smooth normalized
product over $X_d$ of the covers $y_i^2=(1-a_i z_i)(1-b_i z_i)$.
Take the character on which each sign change acts by $-1$.
Equivalently this is the negative part on the double cover defined by
$w=\prod_i y_i$. In the weighted case use rational exponents
$\lambda_{ij}$ strictly between zero and one whose row sums are integers.
Take roots of order $l_i$ the least row denominator, with
$y_i^{l_i}=\prod_j(1-a_{ij}z_i)^{l_i\lambda_{ij}}$, selecting the
character $\chi((\zeta_i))=\prod_i\zeta_i^{-1}$ under deck
pullback as in \cite{Cyc}. The positive character of the finite-field
convention in \cite{Count} is its dual. They agree for pairs of
weights $1/2$. Within each row the slopes
must be nonzero and distinct and the transversal exclusion still applies.

We use concentration in degree $n=d-1$, the Hodge polynomial and
generation for quadratic pairs from \cite{Cyc}. In particular the
rank calculation here does not require the relative Fourier argument
for general weights. In odd characteristic use $\ell$-adic cohomology
with $\ell$ distinct from two and the characteristic. For $Q=q^s$
let $\chi_Q$ be the quadratic character extended by zero and put
\[
 T_Q=\sum_{\substack{\prod z_i=1\\z_i\in\F_Q^\times}}
  \chi_Q\left(\prod_i(1-a_i z_i)(1-b_i z_i)\right).
\]
Denote by $C_Q$ the sum on $X_d(\F_Q)$ with local factors one
and $\chi_Q(a_i b_i)$ at zero and infinity. By \cite{Count} this
equals $(-1)^n$ times the middle character trace of geometric
Frobenius $F^s$. For $d=4$ write $e_j$ for the elementary symmetric
functions of the four signs $\epsilon_i^s$ with $\epsilon_i=\chi_q(a_ib_i)$.
The boundary formula of \cite{Count} gives
\begin{equation}\label{CM}
 C_Q-T_Q=e_1+e_2+e_3+Qe_2 .
\end{equation}
\section{Reciprocity and an elliptic Hodge structure}\label{reciprocity}
The following equation is the conic condition of \cite{Tower} for $d=3$.
Write $n=d-1$, $A_i=a_i b_i$ for quadratic pairs and impose
\begin{equation}\label{self}
                 \prod_i A_i=1 .
\end{equation}
Retain the noncollision hypotheses of Section~\ref{setup}.
On the torus define
\[
 \iota(z_i)=\frac{1}{A_i z_i},\qquad
 w^2=\prod_i(1-a_i z_i)(1-b_i z_i),\qquad \iota(w)=w .
\]
This preserves the equation because the $i$th factor changes by
$1/(A_i z_i^2)$. Inversion negates the fan, sending the grid of
ordered pairs to its transpose. Thus it preserves the staircase
subdivision. Scaling is a torus translation, so the involution
extends on $X_d$. It lifts to the normal double cover by normalization.
No equivariant choice of the subsequent blowups is required.

\begin{theorem}\label{split}
Over $\mathbb C$ let $V$ denote the middle character of the smooth
product cover as in Section~\ref{setup}, using Betti cohomology.
Its $\iota$-eigenspaces of signs $(-1)^n$ and $-(-1)^n$, respectively,
have Hodge polynomials
\[
 \frac{B_d(t)+(1+t)^n}2,\qquad
 \frac{B_d(t)-(1+t)^n}2,\qquad
 B_d(t)=\sum_{j=0}^{\lfloor n/2\rfloor}\binom{2j}{j}t^j(1+t)^{n-2j}.
\]
For $d=4$ these have ranks ten and two. After a Tate twist by one
the second is the rational first cohomology of a complex elliptic
curve, determined up to isogeny.
\end{theorem}
\begin{proof}
Choose $\gamma_i^2=A_i$ with $\prod_i\gamma_i=1$. The lift on the
product sends $y_i$ to $y_i/(\gamma_i z_i)$ for
$y_i^2=(1-a_i z_i)(1-b_i z_i)$. It commutes with the deck group $G$.
Two choices differ by a deck transformation in the kernel of the
product character $\chi$. Consequently they agree on $V$, which
is the sign part on the double cover. The lift is defined in
families after adjoining these square roots, giving flat projectors.

No boundary point is fixed, since zero and infinity are interchanged.
The fixed points of the base are exactly $z_i=\delta_i/\gamma_i$,
where $\delta_i=\pm1$ and $\prod\delta_i=1$.
The two slopes are distinct, so none of these points is branched.
The derivative there is $-1$ in every logarithmic tangent direction.
For each base fixed point there is a unique $g\in G$ such that
$g\iota$ fixes the entire fibre. Indeed $\iota$ acts there by the
vector $(\delta_i)$, of product one.

Apply the holomorphic Lefschetz formula \cite{AB} to the sheaf
of $p$-forms on the smooth product cover, averaging over $g\iota$
with weights $\chi(g)^{-1}/|G|$. At each of the $2^n$ base fixed
points there are $|G|$ lifts for that one contributing $g$. The
determinant in the denominator is $2^n$, and the trace on the fibre
of $p$-forms is $(-1)^p\binom np$. Since the character cohomology
is concentrated in total degree $n$, this gives
\[
 (-1)^{n-p}\tr(\iota\mid V^{p,n-p})=(-1)^p\binom np .
\]
The total dimensions are the coefficients of $B_d$ by \cite{Cyc}.
Taking the half-sum and half-difference gives the formulas.
For $d=4$ these are $1+4t+4t^2+t^3$ and $t+t^2$.
The second summand is rational, polarized and of weight one after
the twist. Taking a full lattice in its dual gives a complex torus
of dimension one, hence an elliptic curve. Changing the lattice
changes the curve only up to isogeny. This step alone does not determine the arithmetic model.
\end{proof}

For $d=3$ the second polynomial is $t$, accounting for an extra
rational divisor class by the Lefschetz $(1,1)$ theorem. For $d=4$
the first Hodge derivative from the volume line on the reciprocal
divisor fills the four-dimensional space of type $(2,1)$ in the
first summand. Indeed \eqref{self} is a smooth equation on the
parameter torus, invariant under the $d-1$ independent row scalings.
It leaves four independent parameters after taking the quotient.
The full first derivative is injective on this quotient by \cite{Cyc}.
The derivative along this divisor preserves the splitting because
the projectors are flat there. Thus a period of the volume form
continued \emph{inside} the divisor has rank at most ten. We establish equality below.

\paragraph{Weighted extension.}
Allow each row to consist of disjoint pairs of slopes
$(a_{ij},A_i/a_{ij})$, the two entries of a pair having equal
rational weights $\mu_{ij}$. Assume $s_i=2\sum_j\mu_{ij}$ integral
and impose the same transversality and product hypotheses. In the
normalized product construction of Section~\ref{setup} the lift is
$y_i\mapsto y_i/(\gamma_i z_i)^{s_i}$. Indeed each pair polynomial
is divided by $(\gamma_i z_i)^2$ under inversion. The lift squares
to one, extends by normalization and at a base fixed point contributes
the character sign $\prod_i\delta_i^{s_i}$. When $s_i$ is odd the
corresponding denominator $l_i$ is even, since $l_i s_i$ is even,
so the indicated sign belongs to the deck group. Averaging this
sign over $\prod_i\delta_i=1$ gives one if all $s_i$ have the same
parity, and zero otherwise, by character orthogonality.
Thus in the formulas of Theorem~\ref{split} one replaces $B_d$
by the full weighted Hodge polynomial of \cite{Cyc}. In the
mixed-parity case one also replaces $(1+t)^n$ by zero. Changing
the square roots can then interchange the two labels. This
calculation uses concentration, not irreducibility.

\subsection{The two differential systems on the reciprocal locus}
The bound ten is sharp. More generally both pieces in
Theorem~\ref{split} are generated by tangential differentiation of
specific sections. This argument uses only the row-sum-one case
of \cite{Cyc}.

Normalize $x_i=\gamma_i z_i$ and write $u_i=(a_i+b_i)/(2\gamma_i)$.
For a deformation transverse to the locus allow $\prod x_i=t$,
putting the scale $t$ in the last slot. Equivalently let the
square roots $\gamma_i$ vary with $t=\prod_i\gamma_i$ and write
$(a_i,b_i)=(\gamma_i h_i,\gamma_i/h_i)$. The paired equation becomes
$w^2=\prod_i(1-2u_ix_i+x_i^2)$. Take the local section
\[
 \eta=t^{1/2}\frac{\bigwedge_{i<d}\mathrm d\log x_i}{w}
\]
with the square root one at $t=1$. The variables $u_1,\ldots,u_d,t$
are local coordinates modulo row rescaling and finite choices,
since $u_i\ne\pm1$. Let $\theta=t\nabla_{\partial_t}$ and let
$\partial_i$ mean the flat derivative in $u_i$.

\begin{proposition}\label{two}
For $d\ge3$ the eigensystems on the full reciprocal parameter
space, with the stated exclusions, remain irreducible under connected
finite \'etale base change. The values of $\eta$ and $\theta\eta$
at $t=1$ generate them respectively. A nonzero scalar period of
either of these two sections has continuation and differential
ranks equal to the corresponding dimension in Theorem~\ref{split}.
\end{proposition}
\begin{proof}
In the full space, with the square roots of the pair products
allowed to vary, the coordinate change is locally invertible
modulo row scalings. Flatly identifying cohomology, one has
\begin{equation}\label{Leg}
 \big(\theta^2-\tfrac14+(1-u_i^2)\partial_i^2-2u_i\partial_i\big)\eta=0 .
\end{equation}
Indeed the torus integral divided by $(2\pi i)^n$ on a convergence
region is $t^{1/2}\sum_{k\ge0}t^k\prod_i P_k(u_i)$, with $P_k$
the Legendre polynomials. The differential operator in $u_i$
has eigenvalue $-k(k+1)$ there, directly by differentiating the
generating function $(1-2u_i x+x^2)^{-1/2}$. The scalar identity
is an identity of sections because this torus functional has
full continuation span by the full-family theorem of \cite{Cyc}.
Adjoining the square roots is a finite \'etale change there and
does not affect the assertion. Equivalently pull back to the
original full parameter torus with these roots adjoined, where
row scaling directions are trivialized by scaling $x_i$.

The map $x_i\mapsto1/x_i,\ w\mapsto w/t$ covers $t\mapsto1/t$.
It takes the section at $1/t$ back to $(-1)^n\eta$.
At $t=1$ even normal derivatives thus lie in the first eigenspace
and odd ones in the second. Flatness makes all displayed derivatives
commute. Successively applying \eqref{Leg} reduces each even
normal derivative to tangential derivatives of $\eta$, and each
odd one to tangential derivatives of $\theta\eta$. By generation
for the full family in \cite{Cyc}, the resulting spans exhaust
the respective eigenspaces at every point. This argument uses
the section equation before restriction. Differentiating only
after setting $t=1$ would lose the second piece.

The highest nonzero Hodge spaces of the two pieces are lines in
degrees $n$ and $n-1$ respectively by Theorem~\ref{split}.
The second section lies in filtration $n-1$ by transversality and
its projection there is nonzero by injectivity of the first Hodge
derivative modulo rescalings. On any connected finite
\'etale cover the flat endomorphisms form a constant Hodge structure
by the fixed-part theorem as in \cite{Cyc}. A positive Hodge shift
kills the highest line and therefore all derivatives of its section,
so must vanish. A negative shift vanishes by taking the adjoint for
the flat polarization Hermitian form. A shift of zero acts by a
scalar on the line, locally constant as an eigenvalue of a flat
operator. Subtract it and use generation once more. The commutant
is scalar, so semisimplicity gives irreducibility. These arguments
apply to the smooth product family with the finite choices made,
and descent follows by restriction to a connected common cover.
The orbit of a nonzero functional spans the dual, and generation
identifies rational relations among scalar derivatives with
relations among section derivatives as in \cite{Cyc}. This proves
the rank assertions over the normalized parameter function field.
\end{proof}

In particular the rank-two variation for $d=4$ is nonconstant even
after finite base change. A constant top line could not generate
its second Hodge degree. Thus the associated elliptic Hodge structures
vary. For $d=3$ the rank-one part has constant Hodge type.

\section{Twisted counts}
Return to quadratic pairs over odd finite fields. Both actions
on the middle space commute with Frobenius even when the $\gamma_i$
are not rational, since the ambiguity acts trivially. The same ranks
follow by lifting all parameters multiplicatively, which preserves
\eqref{self}, and using smooth proper base change on the product.
For $Q=q^s$ set
\[
 D_Q=\sum_{\substack{z_i\in\F_{Q^2}^\times,\ \prod z_i=1\\
                          z_i^{Q+1}=A_i^{-1}}}
     \chi_Q\!\left(\prod_i(1-a_i z_i)(1-b_i z_i)\right).
\]
The product belongs to $\F_Q$ by reciprocity. Then
\[
 \tr(F^s\mid V^n_{\iota=\pm1})
            =\frac{(-1)^n}2(C_Q\pm D_Q).
\]
Indeed count fixed points of the $Q$-power map followed by $\iota$
on the base and on its double cover. The base coordinates are exactly
the norm conditions displayed above, and the difference of fixed
point counts is $D_Q$, since $w$ is unchanged by $\iota$. The trace
formula applies by descent over $\F_{Q^2}/\F_Q$ with the order-two
automorphism as cocycle. Equivalently these are ordinary counts on
the two twists. Rational $\ell$-adic cohomology of the double cover
equals the invariants of the kernel of the product character by
finite pushforward and averaging. The difference therefore selects
its sign part. Projection by $(1\pm\iota)/2$ gives the formula.

For $((1,3),(1,3),(1,3),(3,2))$ over $\F_7$ in \cite{Count} the product is
$3^3\cdot6\equiv1$. The norm sums give $D_7=0$ and $D_{49}=-952$.
The positive eigenspace has rank two and traces $0,-686$,
respectively, yielding the factor $1+343t^2$. The other factor
is the quotient of the degree-twelve polynomial in \cite{Count} by this quadratic.
The example $((1,2),(1,2),(1,4),(2,5))$ at $11$ of \cite{Count} has product $6$ modulo $11$ and cannot
be treated this way. On the distinct reciprocal example
$((1,2),(1,2),(1,2),(8,5))$ over $\F_{11}$, no transversal product
is one, $C_{11}=104$ and $D_{11}=-192$. The rank-two polynomial is
$1-44t+1331t^2$, since the invariant alternating pairing on that
eigenspace has multiplier $11^3$. These finite checks do not identify
the Hodge elliptic curve over the residue fields.

\section{An elliptic curve from two convolutions}\label{ell}
\paragraph{The explicit elliptic factor on the reciprocal divisor.}
For $d=4$, reorder the rows so $\epsilon_1=\epsilon_2$,
$\epsilon_3=\epsilon_4$, possible by \eqref{self}. Choose
$\gamma_i^2=a_ib_i$, $\prod\gamma_i=1$, and set $h_i=a_i/\gamma_i$.
For $\tau x=x+x^{-1}$ put
\[
 Q_{ij}(v)=(v-\tau(h_i h_j))(v-\tau(h_i/h_j))
 \qquad (ij=12,34).
\]
Both roots belong to $\F_q$, since $\gamma_i^q=\epsilon_i\gamma_i$.
Changing square roots negates both root sets simultaneously or leaves
both unchanged.

\begin{theorem}
Let $E$ be the smooth projective model of
$k^2=Q_{12}(v)Q_{34}(v)$. Then for every $Q=q^s$,
\[
 -\tfrac12(C_Q+D_Q)=Q\bigl(Q+1-\#E(\F_Q)\bigr).
\]
Thus the rank-two Frobenius factor is that of $H^1(E)(-1)$.
\end{theorem}
\begin{proof}
The two roots within each pair differ by
$(h_i-h_i^{-1})(h_j-h_j^{-1})\ne0$. A root shared by the two
quadratics would give a forbidden transversal product. Thus the
quartic defines a genus-one curve with two rational points at infinity.

Write $F=\F_Q$, $\chi=\chi_Q$ and $\eta=\epsilon_1^s=\epsilon_2^s$,
$\theta=\epsilon_3^s=\epsilon_4^s$. Put
\[
 U_{\sigma,\eta}=\{u\in\F_{Q^2}^\times:u^Q=\eta u^\sigma\},
 \qquad G_\sigma=U_{\sigma,1},\qquad \sigma=\pm1.
\]
In normalized coordinates $u_i=\gamma_i z_i$ the ordinary and twisted
conditions are $u_i\in U_{+,\epsilon_i^s}$ and $u_i\in U_{-,\epsilon_i^s}$,
respectively. The product is one, so the factors $u_i$ in
$u_i(\tau u_i-\tau h_i)$ cancel. For the first pair write $A=\tau h_1$,
$B=\tau h_2$. For $x\in G_\sigma$ define
\begin{align*}
 S_\sigma(x)&=\sum_{u\in U_{\sigma,\eta}}
        \chi((\tau u-A)(\tau(x/u)-B)),\\
 H(r)&=\sum_{v\in F}\chi((r-v)Q_{12}(v)).
\end{align*}
The product inside $\chi$ lies in $F$, since each factor transforms
by $\eta$ under $Q$-power. Write $J(x)=\chi(x)$ if $x=\pm1$ and
$B=xA$, zero otherwise. We claim
\[
 S_+(x)=H(\tau x)-2\eta\chi(x)+Q\eta J(x),\qquad
 S_-(x)=-H(\tau x)+Q\eta J(x).
\]

Count solutions of $\tau(x/u)-B=z(\tau u-A)$, weighted by
$\eta\chi(z)$ over $z\in F$. Indeed for $\tau u\ne A$ the ratio is
in $F$ and $\chi((\tau u-A)^2)=\eta$. For $\tau u=A$ the weighted
sum is zero, including when every $z$ works. Put $r=\tau x$.
Clearing denominators gives a binary quadratic with affine equation
\[
 (1/x-z)u^2+(Az-B)u+x-z=0,\qquad
 \Delta=(A^2-4)z^2+(4r-2AB)z+B^2-4 .
\]
In the plus case put $u=\gamma_1 t$. The coefficients now lie in
$F$ with discriminant $\gamma_1^2\Delta$. Hence the projective root
count for a nonzero quadratic is $1+\eta\chi(\Delta)$. Removing zero
and infinity costs $2\eta\chi(x)$ after weighting.
In the minus case choose $\alpha^{Q+1}=\eta$ and
$h\ne0$, $h^Q=-h$, and parametrize
$u=\alpha(t+h)/(t-h)$ for $t\in\PP^1(F)$. After clearing
denominators and dividing by $\alpha\gamma_1$, the coefficients
lie in $F$. Indeed conjugation interchanges the first and last
terms and fixes the middle one after this division. The discriminant
is $4h^2\Delta/\gamma_1^2$, giving $1-\eta\chi(\Delta)$ roots.
In either case an identically zero quadratic requires adding $Q$
at $z=x=\pm1$, $B=xA$. This gives the claimed correction.

To evaluate $\sum_z\chi(z\Delta)$, put $L=A^2-4$,
$a_0=2r-AB$ and $b_0=Q_{12}(r)$. Then
$a_0^2-4b_0=L(B^2-4)$ and
$(Lz+a_0)^2-4b_0=L\Delta$. Substituting $y=r-v$ in $H(r)$
and discarding $y=0$, the summand becomes $\chi(y+b_0/y-a_0)$.
The map $y\mapsto t=y+b_0/y$ on $F^\times$ has multiplicity
$1+\chi(t^2-4b_0)$ for $b_0\ne0$. Hence
$H(r)=\sum_t\chi((t-a_0)(t^2-4b_0))$, also valid for $b_0=0$
since both sides then omit $t=0$. Use $t=Lz+a_0$ to obtain
$H(r)=\sum_z\chi(z\Delta)$, proving the claim.

Use indices $1,2$ for the two pairs and write $\eta_1=\eta$,
$\eta_2=\theta$. Invariance under inversion gives
\[
 T_Q+D_Q=\sum_{\sigma=\pm1}\sum_{x\in G_\sigma}
                   S_{1,\sigma}(x)S_{2,\sigma}(x).
\]
Together the groups give each trace $r$ twice, including the common
points $\pm1$. At most one $J_i$ is nonzero at any point by
noncollision. Let $m_i$ be its support size. We have
\[
 \sum_{x\in G_+}\chi(x)S_{i,+}(x)=(1+\eta_i)^2=M_i,
\]
since multiplication by $x$ inside the character restores the
two original pair polynomials, each with sum $-1-\eta_i$ on
$F^\times$. Thus
$\sum_{G_+}\chi(x)H_i(\tau x)=M_i+2\eta_i(Q-1)-Q\eta_i m_i$.
Multiplying out, the terms $J_iH_j$ cancel between the two groups
and the remaining $m_i$ terms cancel by this last formula. We obtain
\[
 T_Q+D_Q=2\sum_rH_1(r)H_2(r)-2(\theta M_1+\eta M_2)
                            -4\eta\theta(Q-1).
\]
The boundary \eqref{CM} is $14+6Q,-2+6Q,-2-2Q$ for signs
$(\eta,\theta)=(+,+),(-,-)$ and mixed, respectively. In all cases
$C_Q+D_Q=2\sum_rH_1(r)H_2(r)+2Q+2$.
Finally $\sum_r\chi((r-v)(r-w))=Q\mathbf1_{v=w}-1$ and each
monic quadratic has character sum $-1$. Hence
$\sum_rH_1(r)H_2(r)=Q\sum_v\chi(Q_{12}(v)Q_{34}(v))-1$,
which proves the formula.
\end{proof}

\section{One equation over the parameter space}\label{descent}
The pairing in the preceding proof can depend on the prime. For
an arithmetic family this dependence must be removed.
Over any field of characteristic different from two with ordered slopes
in that field put
\[
 D=\prod_i(a_i-b_i),\qquad
 e_1=\tau(h_1h_2),\quad e_2=\tau(h_1/h_2),\quad
 e_3=\tau(h_3h_4),\quad e_4=\tau(h_3/h_4).
\]
Here the $e_i$ are branch coordinates, unrelated to the symmetric
functions in \eqref{CM}. Define
\begin{equation}\label{lambda}
 \lambda=\frac{(e_1-e_3)(e_2-e_4)}{(e_1-e_2)(e_3-e_4)},\qquad
 E_*:\quad y^2=-D x(x-1)(x-\lambda).
\end{equation}
Although the individual $e_i$ may require square roots, $\lambda$
belongs to the ground field. Indeed multiplying all four by
$\gamma_1\gamma_2$ gives the four rational expressions
\[
 a_1a_2+b_1b_2,\quad a_1b_2+b_1a_2,\quad
 A_1A_2(a_3a_4+b_3b_4),\quad A_1A_2(a_3b_4+b_3a_4).
\]
The unscaled denominator in \eqref{lambda} is precisely $D$.
The numerator is invariant under permutation of rows. Writing
$(h_1,h_2,h_3,h_4)=(a,b,c,d_0)$, it equals
\[
 \frac{(abcd_0-1)(ab-cd_0)(ac-bd_0)(ad_0-bc)}
            {(abcd_0)^2}.
\]
This follows by factoring the two differences of traces. Interchanging
adjacent letters permutes the last three factors up to an even number
of signs. In particular the formula works with any fixed pairing.
Changing the sign choices with product one leaves it unchanged.

When $e_i$ are rational the quartic in Section~\ref{ell} becomes
\eqref{lambda} by the substitution
\[
 L=\frac{e_2-e_4}{e_2-e_1},\qquad
 x=L\frac{v-e_1}{v-e_4},\qquad
 y=\frac{L(e_1-e_4)k}{(v-e_4)^2}.
\]
Indeed $L(L-1)(L-\lambda)=-L^2(e_1-e_4)^2/D$.
Thus at any finite field in question the proof can use an admissible
pairing and the resulting curve is always $E_*$. In particular the
twist $-D$ is part of the answer. An untwisted Legendre equation
need not give the right trace.

\begin{theorem}\label{family}
On the ordered reciprocal family of four pairs, write $V_+$ for the
$\iota$-invariant middle character. If $\pi$ denotes the elliptic
family \eqref{lambda}, there are isomorphisms
\[
 V_{+,\ell}\simeq R^1\pi_*\mathbb Q_\ell(-1),\qquad
 V_{+,\mathrm B}\simeq R^1\pi_*\mathbb Q(-1)
\]
of lisse sheaves over the good arithmetic base with $2\ell$ inverted
and of rational variations of Hodge structure over the complex base,
respectively.
\end{theorem}
\begin{proof}
Take the torus in the eight invertible slopes defined by
$\prod a_i b_i=1$ over $\zz[1/(2\ell)]$, removing coincidences within
rows and the forbidden transversal products. This affine base is
normal and integral since one slope can be eliminated.
The abelian cover is smooth proper there by the relative toric charts
of \cite{Count}. The invariant summand is a lisse direct summand
by the deck projector and the choice-independent lift of $\iota$
after finite \'etale base change. The cubic defines a smooth elliptic
family because $D,\lambda,1-\lambda$ are units.

The traces agree at every closed point by Section~\ref{ell} and
\eqref{lambda}. Chebotarev density for normal arithmetic schemes
\cite[\S9.3]{Ser} and the characteristic-zero character criterion
give isomorphic semisimplifications. In fact $V_{+,\ell}$ is
absolutely irreducible. By smooth proper comparison over the complex
base, restriction along the topological fundamental group is scalar
extension of the rational representation in Proposition~\ref{two}.
Absolute irreducibility persists under extension of scalars since
the algebra generated by its rational matrices becomes the full
matrix algebra over $\mathbb C$, hence has full dimension already
over $\mathbb Q$. The same dimension argument now gives
irreducibility of the other lisse sheaf from its semisimplification.

For the Betti comparison the equations for a flat morphism between
the two rational local systems are rational linear equations in a
finite-dimensional space. Finitely many suffice by linear algebra.
After extension to $\mathbb Q_\ell$ their solution space has
dimension one by the comparison just obtained and absolute
irreducibility. Thus it is a rational line. It is a Hodge
substructure of weight zero by the fixed-part theorem
\cite[4.2.6, 4.2.8]{Del}, applied to the Hom variation, a summand
of tensor constructions on smooth proper families. A rational
line of weight zero has type $(0,0)$. Its nonzero elements give
the desired isomorphisms. This does not assert that a given
$\ell$-adic comparison comes from a specified algebraic cycle.
\end{proof}

\section{Both local factors in any number of pairs}\label{alllocal}

The small summand has a geometric interpretation even when it
is too large to be elliptic. The companion \cite{Tree} sends its
Tate twist to the distinguished period of a trivalent tree of
dimension $d-3$ by an algebraic correspondence. Here one can
recover its entire Frobenius polynomial without constructing a
resolution of that tree. The two input convolutions must be
performed on different groups. In particular using only the split
torus misses one of the two traces.

Take $d\ge3$ quadratic rows as in Section~\ref{setup}, satisfying
\eqref{self} over the odd field $\F_q$. Put
$\sigma=(-1)^{d-1}$, $N=d\binom{d-1}{\lfloor(d-1)/2\rfloor}$.
Let $V_{\rm big},V_{\rm sm}$ denote the middle characters of signs
$\sigma,-\sigma$ for $\iota$. Their dimensions are
$r_\pm=(N\pm 2^{d-1})/2$ respectively, by Theorem~\ref{split}.

\begin{proposition}\label{normconv}
For $Q=q^s$ let $P_i(z)=(1-a_i z)(1-b_i z)$.
Choose generators $g,h$ of $\F_Q^\times$ and the norm-one
group of $\F_{Q^2}^\times$, respectively. Choose
$\beta_i^{Q+1}=A_i^{-1}$ with $\prod_i\beta_i=1$.
In the rings of polynomials modulo $X^{Q-1}-1$ and $X^{Q+1}-1$
respectively form
\[
 \begin{split}
 R_i&=\sum_{j=0}^{Q-2}\chi_Q(P_i(g^j))X^j,\\
 U_i&=\sum_{j=0}^{Q}\chi_Q\left(
       \frac{P_i(\beta_i h^j)}{A_i\beta_i h^j}\right)X^j .
 \end{split}
\]
Let $B_Q=C_Q-T_Q$ be the explicit compact boundary in
\cite[Theorem A]{Count}, with the signs raised to $s$. Then
\[
 \begin{split}
 \operatorname{tr}(F^s\mid V_{\rm big})&=
 \frac{\sigma(B_Q+[X^0]\prod R_i)+[X^0]\prod U_i}{2},\\
 \operatorname{tr}(F^s\mid V_{\rm sm}(1))&=
 \frac{\sigma(B_Q+[X^0]\prod R_i)-[X^0]\prod U_i}{2Q}.
 \end{split}
\]
Taking these expressions for $1\le s\le r_+$ and $1\le s\le r_-$,
respectively, determines the entire two characteristic polynomials.
\end{proposition}
\begin{proof}
Surjectivity of the norm gives the first $d-1$ choices of $\beta_i$.
Take the inverse of their product in the last slot. The norm there
is correct by \eqref{self}. If $z^{Q+1}=A_i^{-1}$ then
$P_i(z)^Q=P_i(z)/(A_i z^2)$ and $(A_i z)^Q=1/z$.
Thus $P_i(z)/(A_i z)$ belongs to $\F_Q$, also for nonsquare $A_i$.
The extra denominators multiply to one on the product-one locus.
This is important because $P_i(z)$ alone need not be in the base
field there. The coefficient of the identity in the two group
rings now imposes exactly the product constraint. It gives $T_Q$
and $D_Q$ respectively. Changing the $\beta_i$ shifts the individual
indices by integers whose sum is zero modulo $Q+1$, leaving the
coefficient unchanged.

Use the two projectors $(1\pm\sigma\iota)/2$ and the twist factor
$Q^{-1}$ on the small part. This proves the formulas, including
the minus sign in the second numerator regardless of parity.
Finally for $P(t)=\det(1-tF)=\sum c_jt^j$ one has $c_0=1$ and
\[
 jc_j=-\sum_{s=1}^j c_{j-s}\operatorname{tr}(F^s)
\]
by logarithmic differentiation. The ranks bound the number of
coefficients required. If $P_+,P_-$ denote the resulting polynomials,
the full untwisted middle character has polynomial
$P_+(t)P_-(qt)$.
\end{proof}

\paragraph{Two complete rank-seven calculations.}
In five rows the Hodge polynomial of $V_{\rm sm}(1)$ is
$1+5t+t^2$. Use five copies of $(2,3)$ over $\F_5$ and five
copies of $(3,5)$ over $\F_7$. In each case the entries are inverse
powers of a generator with exponents $1,-1$, so a transversal
product has odd exponent and cannot be one. Repeated pairs in
different rows are allowed. The computation gives
\[
\begin{array}{c|rrrr|l}
q & s=1&2&3&4 & P_-(t)\\ \hline
5 &19&111&859&2071&(1-5t)^5(1+6t+25t^2)\\
7 &-25&247&-2185&7207&(1+7t)^5(1-10t+49t^2).
\end{array}
\]
The entries are traces after twisting. For instance
$C_5=-146,D_5=-336$ give $19$ after division of their difference
by $10$. At seven $C_7=-94,D_7=256$ give $-25$.
The script \texttt{norm\_factors.py} supplies all eight pairs
of integers. It constructs a primitive element of $\F_{Q^2}$ by
testing the prime divisors of $Q^2-1$, then uses powers $Q+1$
and $Q-1$ for the two generators. To find $\beta_i$ it takes the
negative discrete exponent of $A_i$ in the first small cyclic
table and uses that exponent on the primitive element of the
extension. The last exponent is chosen to make their sum zero.

Here is why four traces suffice. The cup pairing is nondegenerate
on a reciprocal eigenspace, since the involution is an isometry
and opposite eigenspaces are orthogonal. After twisting in five
rows the multiplier is $q^2$. Thus the multiset of eigenvalues is
stable under $\lambda\mapsto q^2/\lambda$ and
$c_{7-j}=\delta q^{7-2j}c_j$ with $\delta=c_7/q^7=\pm1$.
The first four traces give $c_3\ne0$ and determine the sign by
$c_4/(qc_3)$. The table records two specializations. Rational
factorization there does not imply a generic splitting of the
rank-seven variation.

\paragraph{Comparison with the tree construction.}
On a common good arithmetic open on which the cycles of
\cite[Theorems A and D]{Tree} spread, the polynomial $P_-$
is that of the distinguished image on every tree. For the
four-, five- and six-row path resolutions of that paper it also
gives the whole indicated negative middle part on that open.
This statement uses the isomorphism in low dimensions and smooth
proper base change. The formulas of Proposition~\ref{normconv}
themselves use only the reciprocal product cover, including in
the two examples. We have not checked that these particular
reductions belong to every auxiliary good open. In higher
dimension, identifying the characteristic polynomial on the
remaining cohomology of a chosen tree resolution is a different
problem. The corrected affine tensor of \cite{Tree} has its own
associativity identity, which by itself supplies no Frobenius
comparison with this image.

\subsection{A convolution identity over every odd extension}\label{twotorus}
For normalized reciprocal pairs there is a direct way to compute the
traces modulo the size of the field \emph{after} the twist.
In particular it does not require any good reduction hypothesis
on a resolution of a tree. In this subsection only, write $q$
for the size of the extension under consideration and $\chi$
for its quadratic character, with $\chi(0)=0$. Use labels
$a\in\F_q$ with $a^2\ne4$. We call these labels regular.
Their two reciprocal roots may be conjugate over $\F_q$. Write
\[
 \tau z=z+z^{-1},\quad
 K_b(z)=\chi(\tau z-b),\qquad
 T(a,b,c)=\chi(a^2+b^2+c^2-abc-4).
\]
The function $K_b$ makes sense for every $b\in\F_q$ on both
$G_+=\F_q^\times$ and $G_-=\{z\in\F_{q^2}^\times:z^{q+1}=1\}$.
Write $*$ for unnormalized convolution on the indicated group.

\begin{lemma}\label{toruslaw}
Let $a$ be regular and $b$ arbitrary. For $\eta=\pm1$
and $z\in G_\eta$ one has
\[
 (K_a*K_b)(z)=\eta\sum_c T(a,b,c)K_c(z)
 -2\,\mathbf1_{\eta=1}\,\mu(z)
 +q\sum_{\epsilon=\pm1}\chi(\epsilon)
       \mathbf1_{z=\epsilon}\mathbf1_{a=\epsilon b},
\]
where $\mu(z)=\chi(z)$ on $G_+$ and the term involving $\mu$
is omitted on $G_-$.
\end{lemma}
\begin{proof}
First let $z\ne\pm1$ and $t=\tau z$. The map
$u\mapsto(r,s)=(\tau u,\tau(z/u))$ bijects $G_\eta$ with the
affine conic
\[
                 r^2+s^2+t^2-rst-4=0 .
\]
Indeed $u=(zr-s)/(z-z^{-1})$ and its inverse is
$(s-z^{-1}r)/(z-z^{-1})$ by the equation. On the nonsplit
torus the two expressions are Frobenius conjugates.
The sum to compute is therefore weighted by
$\chi((r-a)(s-b))$. Use lines $s-b=k(r-a)$ with $k\ne0$.
Every point of nonzero weight occurs once, with weight $\chi(k)$.
If the centre lies on the conic it is counted once for every
$k$, with total weight zero.

The quadratic for $r-a$ has leading coefficient $1+k^2-tk$
and discriminant
\[
 (t^2-4)\big((a^2-4)k^2+(4t-2ab)k+b^2-4\big).
\]
The projective count is one plus the character of this
discriminant, even in the linear case by homogenization. The
conic is nonsingular, so the polynomial is never identically
zero. Remove the point at infinity when $1+k^2-tk=0$. This
occurs only in the split case, for $k=z,z^{-1}$, producing
$-2\mu(z)$. The constant one sums to zero with the weights.
Since $\chi(t^2-4)=\eta$, the remaining sum divided by $\eta$
is, with $w=(a^2-4)k/4$,
\[
     \sum_{w\ne0}\chi(w+A+B/w),\qquad
     A=t-ab/2,\qquad B=(a^2-4)(b^2-4)/16 .
\]
If $B\ne0$, counting the inverse images of $x=w+A+B/w$
gives $\sum_x\chi(x)\chi((x-A)^2-4B)$, as $\sum_x\chi(x)=0$.
For $B=0$ both expressions equal $-\chi(A)$. Substituting
$x=t-c$ gives exactly $\sum_c T(a,b,c)K_c(z)$.

It remains to justify the exceptional term at $z=\epsilon=\pm1$.
Put $b'=\epsilon b$. The number of preimages of $r$ under
$\tau$ on $G_\eta$ is $1+\eta\chi(r^2-4)$. Thus the answer is
\[
 \chi(\epsilon)\left(q\mathbf1_{a=b'}-1+
  \eta\sum_r\chi((r^2-4)(r-a)(r-b'))\right).
\]
Add one to the sum over $r$ to include infinity. If $a\ne b'$,
use $y=(r-a)/(r-b')$. The resulting projective quartic sum is
\[
 \sum_{y\ne0}\chi((a^2-4)/y+8-2ab'+(b'^2-4)y).
\]
Indeed the two missing projective points are roots of the
transformed quartic. Set $w=(a^2-4)/(4y)$ and use the preceding
inverse-image calculation with $A=2-ab'/2$ and
$B=(a^2-4)(b'^2-4)/16$. This gives
\[
      \sum_x\chi\big(x(x^2+(ab'-4)x+(a-b')^2)\big).
\]
If $a=b'$ the projective sum is $-\chi(a^2-4)$ by omitting
$r=a$ from the monic quadratic sum and including infinity.
The last cubic gives the same answer directly.
Multiplying the cubic sum by $\chi(\epsilon)$ and putting
$c=\epsilon(2-x)$ gives $\sum_c T(a,b,c)K_c(\epsilon)$.
The removed infinity and the constant term together contribute
$-(1+\eta)\chi(\epsilon)$, proving the lemma in every case.
\end{proof}

\begin{theorem}\label{treeallq}
Let $d\ge3$ and all $a_i=h_i+h_i^{-1}$ be regular.
Let $S_d$ be the affine sum of the product of $T$ over a
trivalent path with these leaf labels. Put
$U_\eta=(K_{a_1}*\cdots*K_{a_d})(1)$ on $G_\eta$ and
$\sigma=(-1)^{d-1}$. Then
\[
 U_++(-1)^d U_-
 \equiv 2qS_d+
   \sigma\big(2^d-2+q(2^d+4-4d)\big)\pmod{q^2}.
\]
Under the transversal exclusion, for the normalized reciprocal
pairs $(h_i,h_i^{-1})$ this gives
\[
 \tr(F_q\mid V_{\rm sm}(1))\equiv
           (-1)^{d-1}S_d-(d-3)\pmod q .
\]
Here $F_q$ is geometric Frobenius over the field of size $q$.
\end{theorem}
\begin{proof}
Denote the left side of the first formula by $H_d$. We need a
stronger induction allowing the first label $b$ to be arbitrary
and all others to be regular. Put
\[
 b_j=(-1)^{j-1}(2^j-2),\qquad
 e_j=(-1)^{j-1}(2^j+4-4j).
\]
We claim for $j\ge3$, with the first two leaves joined at the
first vertex of the path,
\[
 H_j\equiv 2q S_j+b_j+q e_j+
          q b_{j-1}\mathbf1_{b=\pm2}\pmod{q^2}.
\]
For one factor $H_1=0$, and the preimage count in the lemma
gives $H_2=2q\mathbf1_{a=b}-2$. In particular the reduction
modulo $q$ is $b_j$ also in these two cases.

Apply the lemma to $b$ and the next regular label $a$,
and convolve with all remaining factors at one. The term
with $\eta$ gives $\sum_c T(a,b,c)H_{j-1}(c,\ldots)$.
For each remaining regular label $v$ the split moment is
\[
 \sum_{z\ne0}\chi(z)K_v(z)=
         \sum_{z\ne0}\chi(z^2-vz+1)=-2.
\]
Thus the extra split term is $-2(-2)^{j-2}$. The two point
masses in the lemma together contribute
$q b_{j-2}\sum_{\epsilon=\pm1}\mathbf1_{a=\epsilon b}$
modulo $q^2$. In fact translation by $\epsilon$ changes one
remaining label $v$ to $\epsilon v$ and contributes
$\chi(\epsilon)$, cancelling the prefactor. The modified label
is still regular. Both masses are counted if both
equalities hold.

For $j=3$, substitute the exact $H_2$ and use
$\sum_cT(a,b,c)=-1+q\mathbf1_{b=\pm2}$ to obtain the claim.
For $j\ge4$ the affine part contracts to $2qS_j$. The prior
exceptional term contributes $q b_{j-2}$ times
\[
      T(a,b,2)+T(a,b,-2)=
                   2-\sum_{\epsilon=\pm1}\mathbf1_{a=\epsilon b}.
\]
It cancels the dependence on the two point masses. The remaining
coefficients are $b_j=-b_{j-1}-2(-2)^{j-2}$ and
$e_j=-e_{j-1}+2b_{j-2}$, with the stated extra term for
$b=\pm2$. This proves the induction.

For the reciprocal application the formulas for normalized
pairs remain valid if the two slopes in a row are conjugate.
Indeed the polynomial $1-a_i z+z^2$ and the lift $y_i\mapsto y_i/z_i$
are defined over the ground field. Smoothness and concentration
can be checked after splitting. On the base torus the character
trace is the product of the quadratic characters of the row
polynomials, and at zero and infinity their leading values are
one. Hence the compact boundary calculation is unchanged. For
inversion composed with Frobenius the fixed points are in the
torus, and $z_i^{q+1}=1$. The sign on a nonzero row square root
is $y_i^{q-1}z_i$ since the lift divides $y_i^q$ by $z_i^q$.
This equals $z_i^{(q+1)/2}\chi(\tau z_i-a_i)$ by
$y_i^2=z_i(\tau z_i-a_i)$, while a branch point has sign-character
trace zero. The factors $z_i^{(q+1)/2}$ multiply to one by
the product constraint. This verifies both convolutions over the original
field. The compact boundary in
Proposition~\ref{normconv} is
\[
 B_q\equiv (-1)^d\big(2^d-2+q(2^d-2-2d)\big)\pmod{q^2},
\]
by retaining its degrees zero and one in $q$ (the latter
vanishes for $d=3$). All pairs are normalized, so both
convolutions there are $U_\eta$. Thus the small twisted trace
is $\sigma(H_d+B_q)/(2q)$. The constant terms cancel, and
the two linear terms give precisely $-(d-3)$ after division.
The factor two is invertible modulo $q$.
\end{proof}

Only the path is needed for this proof. The four-flag formula
in \cite{Tree} makes the last residue independent of the
trivalent tree. The proof of Theorem~\ref{treeallq} uses no
geometric comparison with the chain.

The independent script \texttt{torus\_test.py} checks the two
point masses, both signs, all unrestricted second labels and
every group argument for primes $3,5,7,11,13,17,19$, giving
$27{,}498$ kernel comparisons. It also tests $2{,}800$ path
congruences through ten leaves including exceptional first labels.

\paragraph{Which slopes do the prime-power blocks see?}
Here is one use of the full norm convolution which requires
only a factor of the answer. Work over $\F_p$ with normalized
pairs $(h_i,h_i^{-1})$ and $d\ge4$. Put $x_i=(h_i+h_i^{-1})/2$,
$m=d-3$, and use any integral lifts of the $x_i$. Form
\[
   W_r=\sum_{0\le n<p^r}(2n+1)\prod_i P_n(x_i),
\]
where $P_n$ here denotes a Legendre polynomial. The elementary trace congruence of
Theorem~\ref{treeallq} and the residual calculation in
\cite[section on slopes below one]{Blockslopes} give the
following rule under the transversal exclusion. It applies also
to conjugate reciprocal pairs.
\[
\begin{split}
 h&=\deg (P_-)_{<1}
    =\min\{r\ge1:W_r\not\equiv0\bmod p^{2r}\}
                  \quad\text{if }(P_-)_{<1}\ne1,\\
 (P_-)_{<1}(T)&=1+\sum_{j=1}^h p^{j-1} c_jT^j,\\
 W_r&\equiv-\sum_{j=1}^{\min(r,h)}p^{2j-1}c_jW_{r-j}
                                                  \pmod{p^{2r}} .
\end{split}
\]
Here $(P_-)_{<1}$ means the factors $1-\lambda T$ with
$v_p(\lambda)<1$ after the twist. When this product is empty
the formal height is infinite and all the indicated blocks vanish
to full precision. The comparison does not use these congruences
to deduce the local polynomial. It identifies top Witt cohomology
of a residual intersection with the slopes below one on the
smaller summand. In particular all $h$ selected slopes equal
$1-1/h$. The pairing reflects these in $m/2$, but gives no
eigenvalues for the unpaired middle range.

For the two rank-seven examples the only unit eigenvalue in
each case comes from the quadratic. One can test the normalization
directly at both primes. Write
$T_p=-6,10$ at $p=5,7$, respectively. Independently computing
the blocks for the repeated lifts $x_i=5,11$, respectively,
gives
\[
\begin{array}{c|rrr}
p & W_1/p\bmod p & W_2/(p W_1)\bmod p^2
                 & W_3/(p W_2)\bmod p^3\\ \hline
5 & 4&19&19\\
7 & 3&10&108
\end{array}
\]
The quotients use cancellation of powers of $p$ before modular
division. Each entry $u$ satisfies $u^2-T_pu+p^2=0$ to the
displayed precision, as checked by \texttt{block\_test.py}.
These finite checks do not identify the whole degree-seven
polynomial from the blocks.

\section{Exact recovery from the residual intersection}\label{fullrecovery}
The single formal recurrence sees a particular slope interval. We now
recover \emph{all} slopes, including the middle ones, by retaining
additional finite data. The two-torus convolution of
Proposition~\ref{normconv} already gives a complete answer for general
reciprocal pairs. Here we show that the residual model of
\cite{Blockslopes} and the corrected tree of \cite{Tree} also give
complete answers in the normalized case. The two corrections are
different. A counterexample below shows why additional information
is necessary for the prescribed block precision.

Let $q$ be any odd prime power and $d\ge4$. Choose $x_i\in\F_q$
with $x_i^2\ne1$. Set $a_i=2x_i$ in the notation of
Section~\ref{twotorus}, so the two slopes in row $i$ are the roots
of $z^2-2x_i z+1$. We impose the transversal exclusion when interpreting
the answer as a Frobenius trace. We do not require split roots.
Put $m=d-3$, $\sigma=(-1)^m$. Define
\[
 M_i=\begin{pmatrix}1&(x_i-1)/2\\1&(x_i+1)/2\end{pmatrix},\quad
 Z_i=\operatorname{diag}(z_i,1),\qquad
 L_j=M_1 Z_1 M_2\cdots Z_{j-1} M_j .
\]
Let $C\subset(\PP^1)^{d-1}$ be cut out by the two off-diagonal
entries of $L_d$, homogenizing each $Z_i$. Write $C^\circ$ for
the open with all $z_i$ finite nonzero. For any $Q=q^a$ let
$\mathcal A_d(Q)$ be the contraction of \cite[section on the exact
finite-field correction]{Tree} with its three extra states and
leaves $2x_i$. The two-leaf convention is the metric. The field
label $t$ below corresponds to the label $2t$ there.

\begin{introtheorem}[Exact trace]\label{exacttrace}
There are explicit polynomials $J_d,E_d,b_{d-1}\in\zz[Q]$
depending only on $d$ such that
\begin{align}
 \# C(\F_Q)&=\# C^\circ(\F_Q)+E_d(Q),\notag\\
 \mathcal A_d(Q)&=\# C^\circ(\F_Q)+b_{d-1}(Q),\label{rescounts}\\
 \tr(F^a\mid V_{\rm sm}(1))
   &=\sigma\big(\# C(\F_Q)-J_d(Q)\big).\label{resfull}
\end{align}
Only the last equality uses the transversal exclusion. In particular,
writing $J_d(Q)=\sum j_iQ^i$, the zeta function of the possibly
singular intersection satisfies
\[
 Z(C,t)=\prod_i(1-q^it)^{-j_i}\ P_-(t)^{(-1)^{m+1}} .
\]
The first values of $J_d$ for $d=4,5,6$ are
\[
 1+Q,\qquad 1+15Q+Q^2,\qquad 1-34Q+30Q^2+Q^3 .
\]
This is a zeta identity. In particular the negative coefficient for
six rows cannot be interpreted as a Betti number.
\end{introtheorem}

\subsection{Transfer on the base field}
All recurrences in this subsection use $Q$ as field size.
Put $X(L)=(L_{11}L_{22}+L_{12}L_{21})/\det L$ for invertible $L$,
and
\[
 T(u,v,t)=\chi_Q(u^2+v^2+t^2-2uvt-1).
\]
This is the kernel of Section~\ref{twotorus} after doubling labels.
For the first $j$ rows let $N_j(t)$ count choices in the torus
with $X(L_j)=t$. Let $A_j=(Q-1)^{j-1}$, and let $R_j$ be the total
number of zero entries of the prefixes with repetitions.
Put $M_j^\epsilon$ for the number of diagonal prefixes if
$\epsilon=1$ and antidiagonal prefixes if $\epsilon=-1$.
These numbers have initial values $N_1(t)=[t=x_1]$,
$R_1=M_1^\epsilon=0$. Brackets denote indicators.
With $x=x_{j+1}$ the exact recurrences are
\begin{align}
 R_{j+1}&=4A_j-2R_j,\quad M_{j+1}^\epsilon=N_j(\epsilon x),
       \label{exactzero}\\
 N_{j+1}(t)&=\sum_u T(u,x,t)N_j(u)+A_j-R_j+
                 Q\sum_{\epsilon=\pm1}[t=\epsilon x]M_j^\epsilon.
       \label{exactprefix}
\end{align}
In particular $\#C^\circ(\F_Q)=N_{d-1}(x_d)$.
For the first formula each full row of a prefix gives one zero
of each new entry, at distinct nonzero joining coordinates. A row
with a zero gives none. For the second, the two linear equations
for diagonalization have determinant proportional to
$x-X(L_j)$ and a unique nonzero solution when the determinant
vanishes, since both matrices then have all entries nonzero.
Interchanging the rows gives the other sign.
For the last formula write
$X(L_j Z_j M_{j+1})=ux+az_j+b/z_j$ with
$4ab=(u^2-1)(x^2-1)$ by multiplication.
A prefix with no zero contributes $1+T$. A single zero gives
$T=1-[t=ux]$ as the count. Two zeros give
$(Q-1)[t=ux]=T-1+Q[t=ux]$. These are exactly the terms in
\eqref{exactprefix}. Both signs must be included when $x=0$.

\paragraph{The projective correction.}
Let $f_{r,n}$ count the successful continuations of length $n$
after the first boundary choice has left a rank-one matrix with
column support size $r=1,2$ and full row. Success means that both
off-diagonal entries vanish, allowing the zero matrix. Set
\[
 f_{r,0}=0,\quad f_{r,1}=[r=1],\qquad
 f_{r,n+1}=(Q-1)f_{r,n}
       +2\big((Q+1)^{n-1}+Q f_{r,n-1}\big)\quad(n\ge1).
\]
Indeed starting with a full row, a projective joining coordinate
followed by an invertible matrix visits every projective row once.
There are $Q-1$ full rows and two singleton rows. From a singleton
row the next step has one zero choice giving all subsequent
choices freely, while the other $Q$ choices give a full row.
With a single step left only one singleton direction can succeed,
and only when $r=1$. If the first boundary choice is at $Z_j$ it
selects one column of $L_j$ and then a full row of $M_{j+1}$.
The two boundary choices together thus give
\[
 E_d=\sum_{j=1}^{d-2}
  \big(R_j f_{1,d-1-j}+(2A_j-R_j) f_{2,d-1-j}\big).
\]
This proves the first equality of \eqref{rescounts}, including
all projective choices giving a zero product.

\paragraph{The corrected tree.}
For completeness we give the contraction rule on the path. Let
$P_j(t),D_j,I_j^\epsilon$ be the contractions of the first $j$
leaves with a terminal state $2t,\ast,\epsilon$, respectively.
Here $P_j(t)$ denotes an auxiliary count, distinct from the Legendre
polynomials. The initialization is $P_1=N_1$, $D_1=I_1^\epsilon=0$.
The local tensor and inverse edge metric of \cite{Tree} give
\begin{align*}
 P_{j+1}(t)&=\sum_u T(u,x,t)P_j(u)+[t^2\ne1]D_j+
                       \sum_\epsilon[t=\epsilon x] I_j^\epsilon,\\
 I_{j+1}^\epsilon&=Q P_j(\epsilon x)-D_j,\\
 D_{j+1}&=Q\sum_{u^2\ne1}P_j(u)+(4-Q)D_j-\sum_\epsilon I_j^\epsilon .
\end{align*}
Define $b_1=c_1=D_1=0$ and the universal recurrence
\[
 \begin{aligned}
 b_{j+1}&=-b_j+2c_j+D_j-A_j+R_j,&
 c_{j+1}&=Qb_j-D_j,\\
 D_{j+1}&=Q(A_j-R_j+(Q-2)b_j)+(4-Q)D_j-2c_j .
 \end{aligned}
\]
Then $P_j(t)=N_j(t)+b_j+c_j[t^2=1]$ and
$I_j^\epsilon=Q M_j^\epsilon+c_j$. To check by induction use
\[
 \sum_u T(u,x,t)=-1+Q[t^2=1],\quad
 \sum_{\epsilon=\pm1}T(\epsilon,x,t)
       =2-\sum_{\epsilon=\pm1}[t=\epsilon x].
\]
In the last recurrence use
$\sum_{u^2=1}N_j(u)=R_j-\sum_\epsilon M_j^\epsilon$,
since every prefix with two zeros was counted twice in $R_j$.
This proves the second equality of \eqref{rescounts} on a path.
Associativity in \cite{Tree} gives the conclusion on every tree.
In particular one may compute this answer with
\eqref{exactzero}--\eqref{exactprefix} without the auxiliary states.

\paragraph{From prefixes to the actual trace.}
Let $H_{j+1}(t)$ be the combination
$U_++(-1)^{j+1}U_-$ of Section~\ref{twotorus} on the first
$j$ rows and the additional label $2t$. Define
\[
 u_1=-2,\quad v_1=0,\qquad
 u_{j+1}=-u_j+2v_j-2(-2)^j-2Q(A_j-R_j),\qquad
 v_{j+1}=Q u_j .
\]
We claim the exact integer identity
\begin{equation}\label{exactH}
       H_{j+1}(t)=2Q N_j(t)+u_j+v_j[t^2=1].
\end{equation}
For $j=1$ this is the two-label sum in the proof of
Theorem~\ref{treeallq}. For the induction join $2t$ and $2x$ by
Lemma~\ref{toruslaw}. The resulting expression for $H_{j+2}(t)$ is
\[
 \sum_u T(u,x,t)H_{j+1}(u)-2(-2)^j+
        Q\sum_{\epsilon=\pm1}[t=\epsilon x]\,H_j(\epsilon x_j).
\]
In the last factor the first $j-1$ labels are unchanged. Indeed
translation by $\epsilon$ changes the last label and cancels
$\chi_Q(\epsilon)$, as in Theorem~\ref{treeallq}. For $j=1$
the last term is zero since $H_1=0$. For $j>1$ use
$H_j(\epsilon x_j)=2Q M_j^\epsilon+u_{j-1}$ by
\eqref{exactzero}. The two kernel sums above cancel the two
indicators with coefficient $-v_j+Qu_{j-1}=0$. What remains is
\eqref{exactprefix} multiplied by $2Q$ and the prescribed universal
recurrence. This proves \eqref{exactH}.

Finally put
\[
 B_d=(-1)^d\sum_{k=0}^{\lfloor(d-2)/2\rfloor}
      Q^k\sum_{i=k+1}^{d-k-1}\binom di,\qquad
 J_d=E_d-\frac{u_{d-1}+B_d}{2Q}.
\]
The constant term of $u_{d-1}$ is
$(-1)^{d-1}(2^d-2)$ by its recurrence. All its coefficients are
even, as are those of $B_d$ by complementary pairs and evenness
of the central binomial coefficient. Thus $J_d\in\zz[Q]$.
The compact trace in Proposition~\ref{normconv} is
$\sigma(H_d(x_d)+B_d)/(2Q)$ on the twisted smaller piece.
This proves \eqref{resfull}. Exponentiating the generating series
of counts proves the zeta formula of Theorem~\ref{exacttrace}.
In particular the construction needs no good reduction condition
on an auxiliary tree resolution.

\subsection{Smooth residual models and the six-row boundary}
The zeta identity also detects a concrete change in geometry. We
record the local calculation to distinguish the actual middle
cohomology from an alternating sum.

\begin{theorem}\label{resgeom}
Under the hypotheses of \eqref{resfull}, $C$ is geometrically
integral, normal and a complete intersection with trivial dualizing
sheaf. It is smooth exactly for $d\le5$. For five rows it is a
K3 surface and its second cohomology has polynomial
$(1-qt)^{15}P_-(t)$. For six rows it has precisely $64$ rational
ordinary double points with split tangent quadrics. Blowing them
up gives a smooth projective threefold with zeta function
\[
       \frac{P_-(t)}
       {(1-t)(1-qt)^{94}(1-q^2t)^{94}(1-q^3t)} .
\]
In particular $P_-$ is its full third cohomology polynomial.
\end{theorem}
\begin{proof}
Work geometrically until counting rational points. The two
multilinear equations are a regular sequence. Indeed every
coefficient in either entry is a product of nonzero entries,
so no boundary divisor is a component. On the torus solving
for the last joining coordinate gives exactly the single
condition $X(L_{d-1})=x_d$ and a unique solution as in
\eqref{exactzero}. This is a nonconstant equation since at
each step the two Laurent coefficients are generically nonzero.
Adjunction gives the dualizing sheaf. The Koszul complex has
terms $\mathcal O(-2,\ldots,-2)$, two copies of
$\mathcal O(-1,\ldots,-1)$ and $\mathcal O$.
By the cohomology of $\PP^1$ and K\"unneth the structure sheaf
of $C$ has a single copy of the ground field in degrees $0,m$
and vanishes otherwise. In particular $C$ is connected.

\emph{The torus.} Write $H=\operatorname{diag}(1,-1)$,
$H_j=L_jHL_j^{-1}$ and $H_0=H$. A point of $C^\circ$ has
$H_d=H$. The logarithmic derivatives of $L_d$ multiplied on
the right by its inverse are $(1+H_j)/2$, $1\le j<d$.
The last matrix $L_d$ is diagonal, so rank failure in the
two equations would give a nonzero off-diagonal $R$ orthogonal
to all the $H_j$ for $(A,B)=\tr(AB)/2$. In particular
$L_j^{-1}RL_j$ is off-diagonal for every $j$.
The matrix $R$ cannot be nilpotent: its kernel would be a
coordinate line and $M_1$ would carry a coordinate line to one,
contrary to its nonzero entries. Diagonalize $R$ over the
algebraic closure. The orthogonal trace-zero plane then consists
of off-diagonal matrices, so in this basis the off-diagonal
entries of $H_j$ are $w_j,w_j^{-1}$ since $H_j^2=1$.
Now $(H_{j-1},H_j)=X(M_j)=x_j$ because $Z_{j-1}$ commutes
with $H$. Thus $w_j/w_{j-1}$ is a row root, and their product
is one. This contradicts the exclusion.

\emph{Boundary strata.} Suppose $r\ge1$ joining coordinates
are at the boundary. Absorb fixed permutations into the
adjacent factors to write the product locally as
\[
        B_0 D_1 B_1\cdots D_r B_r,\qquad
           D_i=\operatorname{diag}(1,\delta_i),\qquad \delta_i=0
           \ \text{on the stratum}.
\]
Each $B_j$ is invertible and consists of a block of $\ell_j$
rows with nonzero internal joining coordinates, $\sum\ell_j=d$.
Write $u,u'$ for the two columns of $B_0$ and $v,v'$ for the
two rows of $B_r$. At the point the product is
$uv\prod_{j=1}^{r-1}s_j$, where $s_j=(B_j)_{11}$.
A zero of any specified block entry requires $\ell_j\ge2$
and cuts out a smooth hypersurface in that block. In fact
vary the final joining coordinate: at a zero the two terms in
the entry are nonzero and cancel, since the preceding matrix is
invertible and the last row factor has all entries nonzero.
For a two-row block the zero occurs at exactly one nonzero
rational coordinate. The same reasoning applies to a specified
zero of $u$ or $v$.

Denote off-diagonal projection by $\pi$. If no $s_j$ vanishes,
$u,v$ must be supported on the same singleton index. Moving
the two outer factors separately gives rank two. If two or
more vanish, every internal variation leaves a zero. A boundary
variation can remove at most two adjacent zeros, and in that
case it gives a multiple of $\pi(uv)$. These points are singular.

For exactly one zero $s_j$, internal motion gives $\pi(uv)$.
A switch at $D_j$ also gives $\pi(u'v)$ up to a nonzero factor
if $j=1$, and otherwise only a multiple of $\pi(uv)$.
A switch at $D_{j+1}$ gives $\pi(uv')$ if $j=r-1$, with the
same convention. This follows by differentiating the diagonal
projectors and using invertibility of $B_j$. All other switches
leave the zero in place. For $r=2$ failure therefore requires
and suffices that $u,v$ are opposite singletons. Indeed varying
the column gives both off-diagonal coordinates when the row is
full, and conversely. Two aligned singletons still give rank
two. For $r>2$ the precise failure conditions are a singleton
$v$ when $j=1$, a singleton $u$ when $j=r-1$, and no further
condition for $1<j<r-1$.

Each singular pattern thus imposes at least five independent
conditions in the ambient product. There are $r$ boundary
conditions and at least two more for multiple zeros, three
more for one zero with $r=2$, two more for one end zero
with $r>2$, or one more for an interior zero with $r\ge4$.
The complete intersection is Cohen--Macaulay and regular in
codimension one, hence normal. Together with connectedness this
gives geometric integrality. Singularity occurs for every $d\ge6$
by taking block lengths $(1,2,2,d-5)$ with both inner entries zero.

\emph{Six rows.} Equality in the five-condition bound gives
the following exhaustive list. Each boundary has two possible
values. A required singleton has two orientations, subject to
the indicated opposite condition.
\[
\begin{array}{lcr}
 (\ell_0,\ldots,\ell_r)&\text{additional requirements}&\#\\ \hline
 (1,2,2,1)& s_1=s_2=0&8\\
 (2,2,2)&s_1=0,\ u,v\ \text{opposite singletons}&8\\
 (1,2,1,2)&s_1=0,\ v\ \text{singleton}&16\\
 (2,1,2,1)&s_2=0,\ u\ \text{singleton}&16\\
 (1,1,2,1,1)&s_2=0&16
\end{array}
\]
All these choices are rational by the two-row observation.

We verify the tangent quadrics. In each case one equation has
a nonzero linear term. Eliminate it and take the quadratic part
of the other equation. All changes of variables below are over
the ground field.
\begin{enumerate}
\item In the first row put $s=s_1,t=s_2$ and write
$\alpha,\beta,\gamma$ for the three switches in order.
The linear term is a nonzero multiple of $\beta\pi(uv)$.
Since $u,v$ are full, eliminate $\beta$ and project along
$\pi(uv)$. Multiplication of the three diagonal matrices
with the two inner blocks gives
$A\alpha t+B\gamma s+C'\alpha\gamma$.
Indeed the term $st$ multiplies $uv$, the two single outer
switches replace one of the vanishing entries by its nonzero
off-diagonal neighbour, and switching both replaces both.
The coefficients $A,B$ are nonzero because
$\pi(u'v),\pi(uv')$ are each independent of $\pi(uv)$.
\item For $(2,2,2)$ switch the two outside indices together
if needed. Normalize $u=(1,s)^{\mathsf t}, v=(t,1)$ by units.
With switches $\alpha,\beta$, the upper right equation eliminates
the middle zero entry. The lower left has quadratic part
$A\alpha t+B\beta s+C'\alpha\beta$, with $AB\ne0$ by
invertibility of the three blocks.
\item For $(1,2,1,2)$ denote the switches by
$\alpha,\beta,\gamma$. The rows of $B_2D_3B_3$ have the form
$V,hV+\gamma W$, with $V,W$ independent, since $B_2$ has
all entries nonzero. After scaling and possibly switching
indices take $V=(1,t)$, where $t$ is a local parameter by
the simple outer zero. Put $B_1=(\begin{smallmatrix}s&b\\c&e\end{smallmatrix})$.
The product becomes
\[
 ((s+\beta bh)u+\alpha(c+\beta eh)u')V+
                      \beta\gamma(bu+\alpha e u')W .
\]
Eliminate $s$ using the lower left equation. The upper right
quadratic is $A\alpha t+B\beta\gamma$. The first coefficient
uses $\det(u,u')\ne0$ and the second uses the full column $u$
and $W_2\ne0$. Both are nonzero. Transposition treats the
reversed block lengths.
\item For $(1,1,2,1,1)$ the columns on the left of the second
switch have the form $U,hU+\delta_1 U'$, and the rows on the
right of the third have the form $V,kV+\delta_4 V'$.
Both bases are independent and $U,V$ are full. Eliminate the
central zero using the coefficient along $\pi(UV)$. Projection
along this direction leaves the quadratic
$A\delta_1\delta_2+B\delta_3\delta_4$. The factors are nonzero
by the two off-diagonal entries of the centre and independence
as in the first case.
\end{enumerate}
Every listed quadratic is split and nonsingular, since a mixed
term $C'\alpha\beta$ can be absorbed by a linear change.
The point blowup resolves each ordinary node: in each affine
blowup chart the exceptional hypersurface is the smooth
projectivized quadratic. Its $(Q+1)^2$ points replace one.
Thus one adds $64(2Q+Q^2)$ to the six-row count.

For five rows the smooth surface is K3 by adjunction and
$H^1(\mathcal O_C)=0$. In both smooth models the degree factors
of the zeta function are separated by their weights
\cite{Weil}. The reciprocal summand is pure of weight $m$
by its construction in smooth projective cohomology followed by
the twist. Theorem~\ref{exacttrace} now gives the asserted
polynomials, without requiring a lift of a tree correspondence.
\end{proof}

\begin{corollary}[A small projective resolution in six rows]\label{smallres}
Under the same six-row hypotheses there is a projective crepant
resolution $C^+\to C$ defined over the base field, with
\[
 Z(C^+,t)=\frac{P_-(t)}
 {(1-t)(1-qt)^{30}(1-q^2t)^{30}(1-q^3t)} .
\]
It has trivial canonical bundle and vanishing $H^1,H^2$ of
the structure sheaf.
\end{corollary}
\begin{proof}
Use the five joining coordinates in their original order.
For each $i=1,2,3$ put $Z_i,Z_{i+2}$ independently at either
boundary value. Between them the scalar selected by these
projectors is one entry of $M_{i+1}Z_{i+1}M_{i+2}$. Set it to
zero. Its unique nonzero joining coordinate is rational and
the full matrix product vanishes. This gives twelve smooth
surfaces isomorphic to $(\PP^1)^2$ inside $C$, since two other
coordinates are free. Every node in the table of
Theorem~\ref{resgeom} belongs to one of them: each row has a
zero entry in an inner block of length two.

Blow up these surfaces successively, using their strict
transforms in any fixed order. Away from the unresolved nodes
each centre is a Cartier divisor in a smooth threefold, so
there is no change there. At a node on the chosen surface,
eliminate the equation with nonzero linear part. In the
completed smooth four-dimensional ambient ring choose parameters
$x,y$ cutting out the smooth surface. The node equation has
the form $xu+yv=0$, where $u,v$ vanish at the node.
The four linear parts of $x,y,u,v$ are independent, since
otherwise the quadratic part would be degenerate. Thus these
are themselves formal parameters. Blowing up $(x,y)$ gives
on the chart $y=tx$ the equation $u+tv=0$ and on $x=sy$
the equation $su+v=0$. These charts are smooth with a single
exceptional projective line. The calculation in completion
suffices by flat base change for the blowup and the regularity
criterion on completed local rings. Unresolved points outside
the centre keep their original neighbourhoods, so the process
resolves every node.

The map is projective and has no exceptional divisors, hence
is crepant by extension of the canonical bundle comparison
across codimension two. Its direct image of the structure sheaf
is the structure sheaf by normality. The higher direct images
vanish by formal functions: the two displayed charts give normal
bundle $\mathcal O(-1)^{\oplus2}$ on each exceptional line,
and the ideal of the fibre is generated by the maximal ideal
of the node. The successive graded pieces of its thickenings
are therefore sums of $\mathcal O(j)$ for $j\ge0$ and have
no higher cohomology. Now use the Koszul calculation above.
Finally each replaced point adds $Q$ to the count, giving the
stated formula by Theorem~\ref{exacttrace}.
\end{proof}

\subsection{A finite collection of generalized Legendre blocks}
We give a second way to use Theorem~\ref{exacttrace}. It works
with coefficients of the lifted matrices, with no character
sums over extension fields. The input now includes nonzero
angular modes and free truncation lengths.

Write $q=p^f$ and lift the $x_i$ arbitrarily to the integers
of the unramified extension with residue field $\F_q$. Use
the same matrices over this ring. On homogeneous degree $2n$
polynomials take the action $\rho_n$ of a matrix on the symmetric
power of its column space, divided by the determinant to the $n$th
power. Index the basis by $-n\le j\le n$ using
$e_1^{n+j}e_2^{n-j}$. The diagonal joining matrix acts by $z^j$.
For $l\ge1$ let $\Pi_{n,l}$ be diagonal projection onto
$l\mid j$. Define
\[
 \begin{split}
 D_{n,l}&=\big(\rho_n(M_1)\Pi_{n,l}\rho_n(M_2)
     \cdots\Pi_{n,l}\rho_n(M_d)\big)_{0,0},\\
 \mathcal W_{N,l}&=\sum_{n=0}^{N-1}(2n+1)D_{n,l},\qquad
 \mathcal W_{0,l}=0.
 \end{split}
\]
The convention retaining only $j=0$ gives the ordinary weighted
blocks starting at zero. Indeed, for an invertible matrix
$L=(\begin{smallmatrix}a&b\\c&e\end{smallmatrix})$,
\[
 \rho_n(L)_{0,0}=\sum_{k=0}^n\binom nk^2
        \frac{(ae)^k(bc)^{n-k}}{\det(L)^n}=P_n(X(L)),
\]
by the binomial formula for Legendre polynomials.
Consequently $D_{n,l}$ adds the Laurent coefficients of
$P_n(X(L_d))$ with every exponent divisible by $l$.
In particular all the additional modes enter only at $n\ge l$.

\begin{theorem}[Finite recovery at every slope]\label{enhanced}
For $Q=q^a$ put $l=Q-1$ and fix a positive precision $b$.
Set $K=(2b-1)l$ and
\[
  \sum_{j=b}^{2b-1} \binom{2b-1}j s^j(1-s)^{2b-1-j}
                       =\sum_{j=b}^{2b-1}\alpha_j s^j.
\]
Form the following sums over the lifted coefficients:
\[
 U_{N,l}=\sum_{n=0}^N
  \frac{(-1)^n(N!)^2}{(N-n)!(N+n+1)!}
           (\mathcal W_{n+1,l}-\mathcal W_{n,l}).
\]
Then
\begin{equation}\label{liftblocks}
 \# C^\circ(\F_Q)\equiv
 \frac{R_d}{2}-A_d+l^{d-1}\sum_{j=b}^{2b-1}\alpha_j U_{jl,l}
                         \pmod {p^b}.
\end{equation}
The blocks through $K+1$ modulo
$p^{b+\lfloor\log_p(2K+1)\rfloor}$ suffice. Each internal
projection uses at most $4b-1$ states.

Under transversal exclusion, use $1\le a\le r_-$ and any $b=b_a$
with $p^b>2r_- Q^{m/2}$. These data recover $P_-$ exactly,
including all intermediate slopes, with no ordinarity hypothesis.
\end{theorem}
\begin{proof}
Put $Y=(1-X(L_d))/2=-(L_d)_{12}(L_d)_{21}/\det L_d$.
The exact triangular inversion
\[
 y^N=\sum_{n=0}^N
      \frac{(-1)^n(2n+1)(N!)^2}{(N-n)!(N+n+1)!}
                     P_n(1-2y)
\]
follows from orthogonality on $[0,1]$. Indeed Rodrigues' formula
writes $P_n(1-2y)$ as $(d/dy)^n(y^n(1-y)^n)/n!$.
After $n$ integrations by parts the integral against $y^N$
is the displayed coefficient divided by $2n+1$, by the elementary
beta integral. Hence $U_{N,l}$ sums the indicated congruence
class of coefficients of $Y^N$. Equivalently $l^{d-1}U_{N,l}$
is the sum of $Y^N$ over $(d-1)$-tuples of $l$th roots of unity,
by the geometric series in each variable. In particular $U_{N,l}$
is integral. The denominator loss in each rational prefactor
is at most one digit per power of $p$ through $2N+1$:
\[
 \left\lfloor\frac{N-n}{p^e}\right\rfloor+
 \left\lfloor\frac{N+n+1}{p^e}\right\rfloor-
 2\left\lfloor\frac{N}{p^e}\right\rfloor\le1 .
\]
This proves the precision assertion by the factorial valuation
formula. There are $1+2\lfloor n/l\rfloor$ retained states.

The polynomial in $s$ vanishes modulo $s^b$ and is one modulo
$(1-s)^b$ by the complementary binomial sum. On the above roots
of unity, $s=Y^l$ reduces to zero or one according as $Y$ vanishes
or is a unit. Thus the last term of \eqref{liftblocks} counts
the points with both off-diagonal entries nonzero modulo $p^b$.
The sum of the individual zero counts of these entries is
$2A_{d-1}-R_{d-1}=R_d/2$, by the same final-row calculation
as \eqref{exactzero}. Inclusion and exclusion proves
\eqref{liftblocks}.

Equation~\eqref{resfull} now gives the desired integer trace
modulo $p^b$. Purity bounds its absolute value by $r_-Q^{m/2}$,
so the symmetric representative gives it exactly. Newton's
identities in Proposition~\ref{normconv} finish the proof.
\end{proof}

\paragraph{Using partial precision.}
If a sequence of traces is known only modulo $p^{\lceil fa c\rceil}$
for every $a\ge1$ and some real $c>0$, it already determines
all eigenvalues of normalized slope $v_p(\lambda)/f<c$ with
multiplicity. Indeed the difference of two generating functions
of power sums converges on $|t|_p<p^{fc}$. A differing multiplicity
would leave a pole at $1/\lambda$ there. Conversely factors at
or above the threshold are invisible to these congruences
when the traces of the factors are rational $p$-adic integers.
The pairing multiplies eigenvalues in pairs to $q^m$.
Thus $c=m/2$ still omits the middle slope, while any strict
increase beyond $m/2$ detects it. Theorem~\ref{enhanced} makes
the recovery finite with an explicit additive precision allowance.

\paragraph{An obstruction at the original precision.}
Take $p=7$, $d=5$, and the two residue tuples
\[
                   (-3,0,0,0,0),\qquad(0,0,0,0,0).
\]
The roots for zero have square $-1$, hence order four. In the
first tuple their fourfold product is a sign and neither root
for $-3$ is a sign. In the second tuple an odd product of
these roots cannot be one. Both tuples are admissible.
For each tuple the ordinary initial blocks at $r=1,2,3$ are
zero modulo $7^{2r}$ respectively. To reproduce this small
certificate lift zero to seven and use for each argument $x$
the integer recurrence
\[
 A_0=1,\quad A_1=x,\quad
 A_{n+1}=((2n+1)x A_n-n A_{n-1})/(n+1)
\]
through $n+1=342$. Sum $(2n+1)$ times the five entries at
index $n$ up to each cutoff. Integer values for odd arguments
also follow from the binomial formula. By the height bound
in \cite[section on the factor of slopes below one]{Blockslopes}
both heights are infinite, since $r_-=7$. Therefore for
\emph{every} $r\ge1$ and \emph{every} aligned offset $k\ge0$
the ordinary blocks agree modulo $7^{2r}$, all being zero.
Yet \eqref{exactprefix} and \eqref{resfull} give first traces
$21$ and $-35$ respectively. All seven slopes are one.
In fact the full polynomials, in order, are
\[
            (1-7t)^5(1+7t)^2,\qquad (1-7t)(1+7t)^6.
\]
Here is a short additional verification. At $Q=49$ both torus
counts are $2520$, while $E_5=960$ and $J_5=3137$.
For reproducibility one may enumerate just the following sums
with $x=-3,0$, using $\F_7[i]$, $i^2=-1$, and
$\chi_{49}(u+iv)=\chi_7(u^2+v^2)$:
\[
 \begin{aligned}
 N_2(u)&=1+\chi_{49}(u^2+x^2-1),\\
 N_3(v)&=\sum_u N_2(u)\chi_{49}(u^2+v^2-1)
                       +44+98[x=v=0],\\
 N_4(0)&=\sum_v N_3(v)\chi_{49}(v^2-1)+48^2-184+98 N_2(0).
 \end{aligned}
\]
These are \eqref{exactprefix}. Both second traces are $343$,
the maximum $7\cdot 7^2$. Equality in the complex triangle
inequality forces all seven squared eigenvalues to equal $49$,
so the first traces give the displayed multiplicities.
This proves failure of determination from those residues, even
with offsets. It makes no assertion about exact ordinary blocks
at unrestricted lengths or higher precision.

\subsection{Both polynomials without choosing a norm preimage}
For completeness the larger companion and arbitrary reciprocal
rows in \eqref{self} admit another coefficient calculation.
This version uses both signs of the torus action. It has no
Legendre input. It works also when quadratic factors split only
after extension, provided the row polynomials are rational over
the base and the exclusions hold.

Use the notation $P_i(z)=1-(a_i+b_i)z+A_i z^2$ from
Proposition~\ref{normconv}, lifting $A_i$ multiplicatively to
Teichm\"uller units, so $\prod_i A_i=1$. Lift the middle
coefficients arbitrarily. For precision $b\ge1$ set $h=b$ and
define the polynomial
\[
 \Psi(y)=v^{2h+1}\sum_{j=0}^{b-1}
                \binom{-h-1/2}{j}(v^2-1)^j,
                   \qquad v=y^{(Q-1)/2}.
\]
Its coefficients are integral at odd $p$, for instance by
approximating the binomial exponent by nonnegative integers
$p$-adically. If $y$ reduces to an element of $\F_Q$ then
$\Psi(y)\equiv\chi_Q(\bar y)\bmod p^b$ even when the lift lies
in a larger unramified ring. Indeed a nonunit vanishes to the
required precision. For a unit, $v^2\equiv1\bmod p$ and the
binomial series takes the inverse power with square root
congruent to one. Its product with $v^{2h+1}$ is the unique
sign congruent to $v$.

For $l=Q-1,Q+1$ respectively use Laurent coefficients $f_{i,e}$
in $\Psi(P_i(z))$ and $\Psi(P_i(z)/(A_i z))$, and take
$D_i=1,A_i^{-1}$ respectively. Form
\[
 \mathcal V_l=l^{d-1}\sum_{r=0}^{l-1}
    \prod_{i=1}^d\left(\sum_{e\equiv r\bmod l}
                     f_{i,e}\, D_i^{(e-r)/l}\right).
\]
The two results equal $T_Q,D_Q$ modulo $p^b$, respectively.
In fact sum the monomials over $z_i^l=D_i$, $\prod z_i=1$,
in an unramified ring containing the roots. Such tuples exist
since $\prod D_i=1$. On eliminating $z_d$ the surviving
exponents are exactly those congruent modulo $l$, and replacing
$e_d$ by their common residue in the exponents of $D_i$
has no effect. The norm-fibre arguments reduce to $\F_Q$ by
Proposition~\ref{normconv}. This proves the formula using only
univariate polynomials over the original coefficient ring.

For $1\le a\le r_+$ choose $p^b>2r_+Q^{(d-1)/2}$.
The large trace is then uniquely recovered from the two sums and
$B_Q$. For the twisted small trace divide its numerator by $2Q$,
losing $fa$ digits. This still gives a unique integer because
$r_-\le r_+$. Each untwisted trace is a rational algebraic integer,
hence an integer. For the twisted trace, over a splitting extension
one can normalize by the square roots of the $A_i$ with product one.
Theorem~\ref{exacttrace} then gives integral twisted traces of
every power of that extension Frobenius. The rational generating
function of these power sums has no pole in the open $p$-adic
unit disc, so every twisted eigenvalue of that power, hence also
of the original Frobenius, is integral at $p$. At the other primes
division by $Q$ is harmless. This proves the required integrality.
Newton's identities finish the recovery of $P_+$ and $P_-$.

\section{Jacobian strata in every length and the seven-row fourfold}
\label{sevenres9}
Retain the hypotheses of \eqref{resfull}. We use \emph{small} in
the birational sense of no exceptional divisor.
\begin{theorem}\label{sevenfour}
For seven rows $C$ admits a projective small crepant resolution
$C^+\to C$ over $\F_q$. Its odd cohomology vanishes. In degrees
$2,4,6$ its Frobenius polynomials are
\[
 (1-qt)^{49},\qquad (1-q^2t)^{246}P_-(t),\qquad
 (1-q^3t)^{49}.
\]
Sixteen rational points have fibres of dimension two. The map
is semismall but fails the strict smallness inequality of
intersection cohomology.
\end{theorem}

\subsection{Counting singular strata}
Use the notation of Theorem~\ref{resgeom}. Call each boundary
coordinate a cut. Let $K$ be the set of vanishing inner entries
$s_j$, $k=|K|$. Write $h_u,h_v$ for the indicators that the end
vectors are singletons and $h=h_u+h_v$. Call the pair aligned
if both are supported on the same singleton.
\begin{proposition}\label{ranks9}
For all $d$ sum over positive ordered compositions
$\ell_0+\cdots+\ell_r=d$, $r\ge1$, over $K\subset\{1,\ldots,r-1\}$
and over the three supports (full, first, second) at each end.
Put $A_i=(Q-1)^{i-1}$, $z_1=0$, $z_{i+1}=A_i-2z_i$.
Start at $2^r$ and multiply for each block of size $i$ by
\[
 \begin{cases}
 z_i &\text{specified singleton or vanishing inner entry},\\
 A_i-2z_i &\text{full end},\\
 A_i-z_i &\text{nonvanishing inner entry}.
 \end{cases}
\]
Assign the weight to a singular Jacobian rank as follows, omitting
all unlisted cases.
\begin{enumerate}
\item For $k\ge2$ take rank one for exactly two adjacent zeros
and unaligned ends. In all other cases take rank zero.
\item For $K=\{j\}$ and $r=2$ count opposite singletons at rank one.
\item For $K=\{j\}$ and $r>2$ count $j=1,h_v=1$ or $j=r-1,h_u=1$
at rank one. For $1<j<r-1$ take rank zero for aligned ends and
one otherwise.
\end{enumerate}
\end{proposition}
\begin{proof}
In a specified row of an invertible prefix the two zero events
are disjoint. Appending the last matrix gives one nonzero
joining value for a prescribed zero exactly when both entries
of that row were nonzero. This proves the recurrence and its
independence of the chosen entry by induction. The blocks use
disjoint variables. For $k\ge2$ the only possible nonzero
derivative switches between two adjacent zeros, giving a
nonzero multiple of $\pi(uv)$ if those were all the zeros.
For a single zero use the derivatives in Theorem~\ref{resgeom}.
In the aligned case with $j=1$ the switch gives
$\pi(u'v)\ne0$, and likewise on the right. With no zero all
points are smooth.
\end{proof}
The first sums are
\[
\begin{array}{c|rr}
d&\text{rank zero}&\text{rank one}\\ \hline
6&0&64\\
7&16&264Q-408\\
8&80Q&688Q^2-1744Q+1632\\
9&240Q^2-304&1440Q^3-4704Q^2+7216Q-5264
\end{array}
\]
Hereafter $d=7$. Every singular pattern satisfies
$5\le r+k+h\le6$ by the independent conditions in
Theorem~\ref{resgeom}. Thus $k\le2$.

\subsection{Reduction keeping track of the cuts}
Work locally, checking smoothness after completion if necessary.
Preserve each cut parameter up to a unit. If an inner entry is
a unit, factor its matrix as lower unipotent, diagonal and upper
unipotent. For $D(a)=\operatorname{diag}(1,a)$ we have
\[
 D(a)L(c)=L(ac)D(a),\qquad U(c)D(a)=D(a)U(ac)
\]
for elementary lower and upper shears. Move the two unipotents
outwards. The switches merge into one with parameter their
product up to a unit. At a remaining zero the two off-diagonal
entries are units. A lower row operation kills the bottom
right entry, leaving the top left unchanged. Move this operation
to the left as above, starting with the rightmost zero. Diagonal
scalings give
$H(s)=(\begin{smallmatrix}s&1\\1&0\end{smallmatrix})$.
Absorb scalings into switches and ends. On the cut stratum the
new vanishing entries and vanishing end coordinates are the
old ones times units. Together with the cut parameters they
are part of a regular parameter system by the blockwise
derivative calculation.

\paragraph{One zero.}
Write $\alpha,\beta$ for the products of the $j,r-j$ switches
on its two sides, up to units. The product matrix is
$suv+\alpha u'v+\beta uv'$.
If unaligned, eliminate $s$ with a nonzero entry of $\pi(uv)$.
Taking a determinant with $\pi(uv)$ in the two-dimensional
target leaves, up to signs,
\[
 \alpha v_1v_2\det(u,u')=\pm\beta u_1u_2\det(v,v').
\]
The two monomials have $j+h_v,r-j+h_u$ independent factors.
Each has at least two at a singular point and the sum is at
most five. Absorbing a unit in one factor gives $xy=zw$ with
a free variable or $xy=zwv$ in five variables.

In the aligned singular case $r=3,h=2$. Normalize
$u=(1,X)^{\mathsf t},v=(1,Y)$ after interchanging indices,
absorbing multiples of these vectors from $u',v'$ into $s$
and unit factors into the switches. The equations are
$sX+\alpha=sY+\beta=0$. One of $\alpha,\beta$ has a single
factor. Eliminate it to obtain $xy=zw$ with a free variable.

\paragraph{Two zeros.}
With products of switches $\alpha,\beta,\gamma$ before, between
and after the two zeros, multiplication gives
\[
              (su+\alpha u')(tv+\gamma v')+\beta uv .
\]
For adjacent zeros $\beta$ is a single switch. Here $r=3,h\le1$
or $r=4,h=0$. Eliminate $\beta$ by a nonzero coordinate of
$\pi(uv)$, leaving
\[
       A\alpha v_1v_2 t+B\gamma u_1u_2 s+C'\alpha\gamma=0
\]
with $A,B$ units. If $u$ is full translate $s$ by a multiple
of $\alpha$ to remove the last term. Otherwise translate $t$
by a multiple of $\gamma$. These changes leave the cuts fixed.
This gives the same two binomial types.

For separated zeros the only lengths are $(1,2,1,2,1)$.
Both ends are full. There are $2^4$ rational points.
Take $x_i=(su+\alpha u')_i/u_i$ and
$y_i=(tv+\gamma v')_i/v_i$. These are independent
parameters by invertibility of the two end blocks. After
absorbing a unit and sign into one of the middle switches
the model is
\begin{equation}\label{cube9}
               x_1 y_2=x_2 y_1=b_1 b_2 .
\end{equation}
This exhausts the Jacobian rank zero locus.

\subsection{Global centres and local charts}
\begin{proof}[Proof of Theorem~\ref{sevenfour}]
For two specified cuts at positions $i<l$ with $l-i\ge2$ and
specified values in $\{0,\infty\}$ take the locus $F_{il}$
where the intervening matrix entry selected by the cuts vanishes.
The whole matrix then vanishes. This is a prime divisor of $C$.
Indeed on the internal torus the entry equation is a graph over
an open torus subset by solving at the last join. There are no
additional boundary components since all multiaffine coefficients
are nonzero. The outside coordinates are free. Blow up the reduced
strict transforms of these divisors in order of increasing $l-i$,
breaking ties arbitrarily. Over the smooth part every step is an
isomorphism because a prime divisor is locally Cartier there.

At a given singular point the centres passing through it are
exactly the pairs spanning a zero. To track the ideals, impose
the two selected cuts before multiplying. The middle scalar is
unchanged up to units by the shear reductions, since the outer
shears at a cut are the identity there and diagonal changes
rescale its one-dimensional image. A merged switch vanishes if
any of its constituents vanishes. Thus one reads off the scalar
from the subword between the selected cuts. We list the ideals
in the local ring of $C$.
\begin{enumerate}
\item For one unaligned zero the ideals are
$(\alpha_i,\beta_l)$ with each subscript denoting one factor.
The scalar $s$ already vanishes modulo these two cuts by the
nonzero off-diagonal coordinate of $uv$. In the aligned case
with $\alpha$ the single cut the ideals are $(s,\beta_l)$,
since $\alpha=-sX$ and the change to $s$ was by multiples of
$\alpha,\beta$. The reverse case is symmetric.
\item For adjacent zeros the pairs crossing the first only,
the second only or both give, respectively,
\[
  (\alpha_i,s),\qquad (t,\gamma_l),\qquad
  (\alpha_i,\gamma_l).
\]
For example the first requires $\alpha_i=s=\beta=0$ and the
first two imply the third in the matrix equation. The last
requires $st+\beta=0$ in addition to the cuts, automatic for
the same reason. The translations above preserve the ideals.
\end{enumerate}

In each binomial model write the two products as rows and
columns of factors. The list consists of pairs on opposite
sides, with at least one available pair in every two-by-two
subarray. For a single unaligned zero each side has at most one
non-cut factor. In the aligned case $sY=-\beta_1\beta_2$ up to
interchanging sides and the sole two-by-two array contains
both $(s,\beta_i)$. For adjacent zeros the rows are the $\alpha_i$, $t$
and possibly a vanishing entry of $v$, the columns the
$\gamma_l$, $s$ and possibly a vanishing entry of $u$.
At most one endpoint entry occurs. If present, a subarray
omitting all $\alpha_i$ must use $t$ and a $\gamma_l$, or
the transposed condition holds. This proves the assertion.

Blowing up $(a,b)$ in $aA=bB$ gives charts $A=wB$,
$b=aw$ and $w'A=B$, $a=bw'$. These are the blowup charts
since cancellation removes the exceptional factor and the
remaining rings are domains. In the first chart the other
pairs in row $a$ disappear, the column $b$ becomes $w$,
and the unaffected pairs remain, by taking closure off $a=0$.
In the second chart exchange row and column. Thus an ordinary
node times a line is resolved, and for $xy=zwv$ the one
remaining node times a line is resolved by a subsequent pair.
The fibre at the origin of either model first gives a
$\PP^1$. In the five-factor case one point of it is replaced
by a second $\PP^1$. All descriptions are split over the
residue field.

In \eqref{cube9} the four pairs spanning one zero have ideals
$(x_1,x_2,b_j)$ and $(y_1,y_2,b_j)$, since for instance
$x_1=x_2=0$ is $s=\alpha=0$. The pair spanning both zeros
comes last by the distance rule. By symmetry blow up
$(x_1,x_2,b_1)$ first. The $x_1$ chart has
\[
 x_2=x_1 a,\quad b_1=x_1 b,\quad y_2=b b_2,
 \qquad a y_1=b b_2 .
\]
The $x_2$ chart interchanges indices. The $b_1$ chart has
$x_1=b_1 c,x_2=b_1 d$ and $c y_2=d y_1=b_2$.
These are nodes times a line. The fibre is a $\PP^2$ meeting
the three singular lines at the three coordinate points.
The opposite centre $(y_1,y_2,b_2)$ transforms to
$(y_1,b_2)$ in the first chart and $(y_1,y_2)$ in the last,
and similarly in the second. In the first chart the other
two centres disappear or give $(y_1,b)$, and in the last they
disappear or give $(c,d)$. Thus whichever nonempty such
transform occurs first locally resolves that chart. All later
divisors there are Cartier, including the pair spanning both
zeros. The fibre has count $1+4Q+Q^2$.

This proves smoothness and projectivity. The singular locus
has dimension at most one. The one-dimensional fibres over it
and the sixteen two-dimensional fibres give exceptional locus
of codimension at least two, with equality in the semismall
inequality at the latter points. Since $C$ is Gorenstein, its
canonical bundle pulls back to the canonical bundle by agreement
in codimension one.

It remains to distinguish the five-factor points among the
rank-one points. Their conditions use all six parameters.
Each required zero uses two rows and every other block one.
The finite sum, counting cut values, zero positions and
singleton orientations in that order, is
\[
\begin{array}{cccl}
 k&r&h&\text{count}\\ \hline
1&3&2&8\cdot2\cdot2=32\quad\text{(opposite)}\\
1&4&1&16(2+4+2)=128\\
1&5&0&32\cdot2=64\\
2&3&1&8\cdot4=32\\
2&4&0&16\cdot2=32\quad\text{(adjacent)}
\end{array}
\]
Hence the correction to $\#C$ is
\[
 Q(264Q-408)+288Q+16(4Q+Q^2)=280Q^2-56Q .
\]
Substituting $J_7=1+105Q-34Q^2+49Q^3+Q^4$ from
Section~\ref{fullrecovery} gives the claimed result by
\eqref{resfull} over every extension and purity, since
$P_-$ has weight four. This determines characteristic
polynomials, without a claim about algebraic generators for
the factors of weight four.
\end{proof}

\paragraph{Checks and limits.}
The accompanying \texttt{residual9.py} sums the strata and
compares each cut count with the direct Jacobian enumeration
of \texttt{residual9\_gpu.py} for six through ten rows.
The independent
\texttt{tangents9.py} checks ranks of the restricted Hessians
in characteristics three, five and seven. These finite
checks do not verify a blowup. From eight rows
the condition count allows additional patterns and the
seven-row resolution proof does not apply unchanged.

\section{A simultaneous resolution in arbitrary length}
\label{ambient10}
The local equations in seven rows need not be classified anew
for every additional row. We retain the entire matrix and
resolve its common zero locus in the ambient product of lines.
Removing a common factor from all four entries lowers the
class of \emph{each} of the two defining equations by the
exceptional divisor. This exactly cancels the discrepancy of
a blowup in codimension three.

\subsection{Setting and result}
Let $K$ be a field and $d\ge4$. Put $m=d-3$ and let
$e_1,e_2$ denote the standard coordinate vectors.
All rank and incidence assertions may be checked geometrically. In this section the $M_i$
can be any invertible two by two matrices over $K$ with all
entries nonzero. Write $Z_i=\operatorname{diag}(z_{i0},z_{i1})$
on the $i$th line of $A=(\PP^1)^{d-1}$. Put
\[
 W=M_1 Z_1 M_2\cdots Z_{d-1}M_d,\qquad
 C=\{W_{12}=W_{21}=0\}.
\]
Assume that on the torus (both homogeneous coordinates
nonzero at every join) the two equations have independent
differentials at every geometric solution. For the matrices
of Section~\ref{fullrecovery} this follows from
Theorem~\ref{resgeom}. We call the two coordinate divisors at
a join its cuts. For a cut at $i$, let $a_i\in\{1,2\}$ be
the surviving index of $Z_i$ there. Two specified cuts at
$i<j$ give the closed locus
\begin{equation}\label{center10}
  F_{ij}=\{\text{both cuts},\
     (M_{i+1} Z_{i+1}\cdots Z_{j-1} M_j)_{a_i a_j}=0\}
   \ \subset A .
\end{equation}
The indices on $F_{ij}$ include the choices of cuts. We omit
empty centres, in particular $j=i+1$. Choose any order in
which proper subintervals precede an interval. One may use
increasing $j-i$, with ties broken by the indices and values.

\begin{theorem}\label{global10}
Blow up $A$ successively along the strict transforms of
\eqref{center10} in this order. Each centre is smooth of
codimension three at its turn. Divide the pulled-back matrix
by a local equation of the new exceptional divisor at each
step. The final off-diagonal equations define a smooth
projective strict transform $C^+$, and
\[
           C^+\longrightarrow C
\]
is a crepant resolution without exceptional divisors on
$C^+$. The total reduced boundary on $C^+$ has simple normal
crossings. The construction works relatively over any smooth
parameter base on which the matrix and torus conditions hold
fibrewise. The resulting fibres have trivial canonical bundle
and
\[
 H^i(C^+,\mathcal O_{C^+})=
 \begin{cases}
 K & i=0,d-3,\\
 0 & 0<i<d-3 .
 \end{cases}
\]
\end{theorem}

The normality and connectedness proof of Theorem~\ref{resgeom}
works here as well. To see that the intersection has the
expected dimension, no cut is a component of either equation
because every multiaffine coefficient is nonzero. A common
divisor would therefore meet the torus, contrary to the
differential hypothesis. The Koszul calculation gives
connectedness and nonemptiness. The calculation on boundary
strata uses just invertibility and nonzero entries of the
row factors. It proves regularity in codimension one and
hence geometric integrality by normality and connectedness.
Each $F_{ij}$ is a prime divisor of $C$, by the graph and
multiaffine argument used for Theorem~\ref{sevenfour}. Its
generic point has exactly those two cuts, full ends and
one zero between the cuts. In particular the generic point
is smooth on $C$.

\subsection{A local invariant of the ambient blowups}
We call the strict transforms of the original cuts \emph{active}.
The exceptional components are retained as boundary components,
but are no longer switches in the matrix. A stratum specifies
all boundary components through its points, excluding every
other component. At a point with $r$ active cuts in their
original order the local expression, up to a unit, is
\[
        B_0D(x_1)B_1\cdots D(x_r)B_r,\qquad
        D(x)=\operatorname{diag}(1,x).
\]
Here the $B_i$ are regular invertible matrices depending on
local coordinates, and $x_i$ are equations of the active
cuts. We may absorb permutations and units in the neighbouring
blocks. Put $u=B_0 e_1$, $v=e_1^t B_r$ and $s_i=(B_i)_{11}$
for $1\le i<r$. We prove inductively the following assertions.
\begin{enumerate}
\item The boundary has simple normal crossings. On each
stratum with active cuts the differentials of the vanishing
members of the list
\[
                  u_1,u_2,\ s_1,\ldots,s_{r-1},\ v_1,v_2
\]
are independent on the stratum. All differentials are relative
to the base when parameters vary.
\item On every stratum without active cuts the normalized
matrix is invertible, and the two off-diagonal entries on
that stratum have independent differentials at their common
zeros.
\item For consecutive active cuts an intervening zero can
occur only for an unprocessed pair. At such a zero the
strict transform of its centre is locally given by the two
cuts and the intervening entry.
\end{enumerate}
Initially the block derivative calculation of
Theorem~\ref{resgeom} proves the first assertion. The second
is the torus hypothesis. We explain carefully the role of
strict transforms in the third assertion.

\begin{lemma}\label{centrelemma10}
Assume the first two assertions at a given step, and the
local matrix form above obtained by the cancellations below.
Then the third assertion holds. If an interval is next in
the order, its centre meets only strata where its two cuts
are consecutive among the active ones.
\end{lemma}
\begin{proof}
Away from the exceptional divisors the ambient map is an
isomorphism onto the complement of the already processed
centres. In the local word, on making all exceptional
coordinates invertible, the selected scalar for consecutive
active cuts agrees with the original scalar up to units
modulo the two cuts. Indeed between the two cuts all
nonvanishing switches are absorbed into invertible blocks.
The cancellations below divide by units there and move only
diagonal units across a retained switch. A change of frame
at the cut preserves its surviving line and rescales the
selected scalar. Equivalently one may impose the two rank-one
projectors at the ends of the subword before collecting
the adjoining factors.

At a zero of this scalar, its equation together with the
two cuts is smooth of codimension three, transverse to
the other boundary components by the first assertion. Thus
the locus is the closure of its part off all exceptional
components, even off all the other cuts. It cannot occur
for a processed pair, because the inverse image of its
original centre is then contained in the exceptional boundary.
For an unprocessed pair it is exactly the strict transform
there. The original dense locus with just those cuts is
unaffected by earlier blowups, since any distinct earlier
centre would need another cut or an incompatible cut value.

It remains to exclude a point of the next strict transform
with extra active cuts inside its interval. At any point
where its two cuts are active, the intervening entry of
the normalized word must vanish on that strict transform
by closure from the complement of the exceptional divisors.
If additional cuts occur between them the entry evaluates
to the product of the selected entries for the shorter
consecutive subintervals. Each is nonzero by the preceding
argument, since all proper subintervals have been processed.
This is impossible. The strict transform is contained in
both active cut divisors by closure, proving the claim.
\end{proof}

\subsection{The transformation at a centre}
The word about the indicated pair contains
\[
 D(x)\begin{pmatrix}s&b\\ c&e\end{pmatrix}D(y)
             =\begin{pmatrix}s&by\\ cx&exy\end{pmatrix}.
\]
Here $b,c$ are units at $x=s=y=0$. By the lemma, $x,s,y$
are part of a relative regular parameter system which can
also include every other boundary equation and every other
vanishing test function in the list. The blowup preserves
simple normal crossings, as is seen in these coordinates.
Write $x=\lambda X$, $s=\lambda S$, $y=\lambda Y$, with one
of $X,S,Y$ equal to one in each chart. After dividing by the
exceptional equation $\lambda$ the new block is
\begin{equation}\label{localblock10}
       D(X)\begin{pmatrix} S&b\\c&e\lambda\end{pmatrix}D(Y).
\end{equation}
The middle determinant $se-bc$ is a unit. The two retained
switch equations are exactly those of the strict transforms,
when present. A switch with invertible parameter is absorbed
into a neighbouring matrix. In particular these operations
preserve the subword property used in Lemma~\ref{centrelemma10}:
off the exceptional divisor the replacement is literally
$x=\lambda X,y=\lambda Y$ with the common factor removed,
and $D(\lambda)$ at either end acts on the surviving index
by one. This also proves the same assertion for a longer
interval having just one endpoint in this block. If both
endpoints are outside the replaced block, the interval contains
the whole block or is disjoint from it.

We verify the differential assertions on the new exceptional
divisor. The old entries there depend only on the point of
the centre, independently of $[X:S:Y]$. Old test functions
other than $s$ retain their independence on the centre
whenever they vanish. Statements away from this divisor
are inherited.
\begin{enumerate}
\item If $X=Y=0$, then $S=1$ and the intervening entry
is a unit. The other tests are the old ones.
\item If $X=1,Y=0$, the new column to be tested is
$(S,c)^t$ after application of the block immediately on
the left. Each new scalar test is $L_1 S+L_2 c$ for a
nonzero row $L$. At a zero $L_1\ne0$, so the derivative
in $S$ is nonzero. When this is the outer column at most
one coordinate can vanish, by invertibility. The other
tests are unchanged. With $X=0,Y=1$ the same argument
uses the row $(S,b)$ on the right.
\item Let $X=1,Y\ne0$. First suppose some other cut remains.
The two neighbouring blocks are now joined. Each new test
in the merged block is of the form
\[
             L_1 S R_1+L_1 bY R_2+L_2 cR_1 ,
\]
where $L$ is a nonzero row on the left and $R$ a nonzero
column on the right. If $L_1R_1\ne0$ use $S$. If precisely
one of $L_1,R_1$ vanishes the expression is nonzero. If
both vanish, the differential is
$bY R_2\,dL_1+c L_2\,dR_1$. These two old zero tests are
independent of each other and of all the remaining zero
tests. Only one new zero at most needs to be tested, even
for a merged outer block.
\end{enumerate}

\paragraph{The last two switches.}
If $X=1,Y\ne0$ and no other active cut remains, write the
outer matrices as $P=(u,u')$ and $R$ with rows $v,v'$.
On the new exceptional divisor the off-diagonal equations are
the projection of
\begin{equation}\label{last10}
                 S uv+c u'v+bY uv'.
\end{equation}
This matrix is invertible. If $u$ has two nonzero coordinates
the derivatives in $S,Y$ are independent, since their
determinant up to sign is $b u_1u_2\det R$. If $v$ is full
use the chart $Y=1$ and the derivatives in $S,X$ instead.
If both are singletons on the same index, an off-diagonal
term is a unit, so no solution occurs. For opposite
singletons permute the two ambient indices simultaneously
to place $u$ on the first and $v$ on the second. The upper
right equation has nonzero $S$ derivative. The lower left
has zero $S$ derivative and differential on the centre
\[
                 c u'_2\,dv_1 + bY v'_1\,du_2 .
\]
Both coefficients are nonzero and the old zero tests are
independent on the centre. This proves the second assertion
in the last case and finishes the induction.

\subsection{Smoothness, exceptional locus and adjunction}
\begin{proof}[Proof of Theorem~\ref{global10}]
At the final step every intervening entry at consecutive
active cuts is a unit. When there is at least one such cut
the normalized matrix at the point is a nonzero multiple of
$uv$. Both off-diagonal entries vanish exactly for aligned
singletons. The two vanishing endpoint coordinates have
independent differentials on the stratum. In the absence of
active cuts use the second assertion of the induction.
Consequently the final zero locus is smooth of codimension
two, transverse to every boundary stratum. Every component
meets the torus by transversality. Thus this is the strict
transform, and restriction of the ambient blowups gives a
projective birational morphism to $C$. The same computation
in relative parameters gives smoothness over the base, since
all the stated Jacobian ranks already hold in the fibre
directions. Blowups here commute with parameter change, by
the local coordinate description of each centre.

Consider a divisor on $C^+$ over the boundary. Its generic
point lies on exactly one ambient boundary component. Over
a sole active cut the map is unchanged. Over a sole exceptional
component the preimage point at the creation of that component
had just two active cuts and no older exceptional. Indeed,
other boundary equations are coordinates transverse to the
centre, so their inverse images are their strict transforms.
No later centre meets the locus with no active cut.
In this case the only possible exceptional directions with
$XY\ne0$ are those of \eqref{last10}. With full ends the two
linear equations in the projective direction are independent.
The old point is smooth on $C$ by the same linear terms.
With one singleton and one full end an invertible diagonal
matrix is impossible. Indeed, the lower right entry of
$P^{-1}\operatorname{diag}(h_1,h_2)R^{-1}$ is zero precisely
when $u_2v_2 h_1+u_1v_1 h_2=0$, and $h_1h_2\ne0$ is required.
Opposite singletons cost two independent equations on the
centre and allow only a one-dimensional family of directions.
They cannot account for a divisor. Thus no divisor is contracted.

The hyperplane class of the matrix entries starts at
$\mathcal L=\mathcal O_A(1,\ldots,1)$. At a blowup $\pi$
with exceptional divisor $E$ the new class is
$\pi^*\mathcal L(-E)$, whereas the canonical class acquires
$2E$. Hence $\omega_A\otimes\mathcal L^2$ is pulled back
unchanged throughout. It starts trivial, so the final
adjunction formula gives the trivial canonical bundle.
The isomorphism of canonical bundles on the common
codimension-one open extends across codimension two. This
proves crepancy. To see explicitly that the morphism is an
isomorphism over the smooth part, each strict transform of
$C$ in an ambient blowup is the blowup of the restricted
ideal, by the graph description of blowup on an integral
variety. Alternatively a proper birational morphism with
no contracted divisors to a smooth target is an isomorphism:
push forward a relatively ample divisor and pull the Cartier
divisor back. The two divisors coincide in codimension one,
so no contracted curve exists. Proper quasi-finiteness and
normality finish the argument on this open.

Finally for each ambient blowup,
$R\pi_*\mathcal O(jE)=\mathcal O$ in degree zero and vanishes
in higher degrees for $j=0,1,2$. For $j=0$ the direct image
is given by normality, and the higher direct images vanish
by formal functions: the successive quotients for the
exceptional ideal are nonnegative twists on the projective
plane bundle, with no higher direct images. For $j=1,2$
use the divisor sequences and acyclicity of
$\mathcal O_{\PP^2}(-j)$. The projection formula therefore
transports the cohomology of the inverse first and second
powers of the new entry bundle back to the original product.
The inverse first power is acyclic. The inverse second power
has just a one-dimensional top cohomology group in degree
$d-1$. The final Koszul complex places this last term in
cohomological degree $d-3$, with only the constants left
in degree zero. This proves the assertion.
\end{proof}

\paragraph{Scope of the construction.}
The finite-field formulas below specialize to the normalized
rows. The resolution itself uses no Frobenius input. A singular
torus point remains unchanged by all the blowups. In particular
the torus hypothesis cannot be omitted from this construction.
We do not assume a classification of crepant resolutions or
uniqueness of the birational model.

\subsection{A polynomial for every fibre of the resolution}
\label{fibres10}
We keep the notation of Theorem~\ref{global10}. We describe the
fibre as the set of all surviving choices of exceptional directions.
This gives the same answer for every allowed order of the centres.
The variable $Q$ below can count points over a finite field, or it
can denote the class of the affine line in the Grothendieck ring
of varieties over $K$. We use reduced fibres for these two
purposes. A word with $r\ge1$ active cuts has $r+1$ letters.
The two exterior letters record the column and row supports,
in the order
\[
 e_0=\text{full},\qquad e_1=\text{first only},\qquad
 e_2=\text{second only}.
\]
This use as formal letters is local to the word calculation.
The $r-1$ inner letters are $A$ for a nonzero selected entry
and $V$ for a vanishing one. Subscripts on $A_i$ retain
the counting convention of Proposition~\ref{ranks9}.

Here is the reduction. Words are multilinear in all their
letters. On interior letters define $T$ by
\[
          T(A)=(Q-1)A+V,\qquad T(V)=QA.
\]
On either exterior letter use the rows of the matrix
\[
 R=\begin{pmatrix}Q-2&1&1\\Q-1&0&1\\Q-1&1&0\end{pmatrix},
 \qquad T(e_i)=\sum_j R_{ij}e_j .
\]
The bilinear joining operation $B$ is specified, up to left-right
reversal, by
\[
 B(A,l)=(Q-1)T(l),\qquad B(V,l)=Q(Q-1)l,
\qquad B(e_i,e_j)=H_{ij},
\]
\[
 H=\begin{pmatrix}1&0&0\\0&0&Q-1\\0&Q-1&0\end{pmatrix}.
\]
Here $l$ is any letter. When two endpoints join, the answer
is a scalar and the word terminates. For a word with no $V$
the value depends solely on the two ends and is the corresponding
entry of $P=\operatorname{diag}(0,1,1)$. Otherwise select a $V$
and replace the three letters consisting of it and its two
immediate neighbours by the sum
\begin{equation}\label{rewrite10}
          l V h\quad\longmapsto\quad
          l A h + T(l)h + l T(h) + B(l,h).
\end{equation}
Leave the rest of the word in place. In each term either the
length decreases or the number of $V$'s decreases at the same
length, so this terminates.

\begin{proposition}\label{fibrepol10}
The resulting polynomial $\Phi(w)$ is independent of the
choices in \eqref{rewrite10}. At a boundary point of word $w$
in the original ambient space it gives the class of the fibre
of $C^+$ and, over a finite field, its point count. Over any
such support stratum the same identity holds relatively, by
multiplication with the class of the stratum. For a nonempty
geometric fibre its dimension equals $\deg_Q\Phi(w)$.
\end{proposition}
\begin{proof}
Start with the actual order of blowups and take the next
centre through the point. It corresponds to a letter $V$ by
Lemma~\ref{centrelemma10}. On the exceptional plane in
\eqref{localblock10} there are four possibilities.
\begin{enumerate}
\item At $X=Y=0$ the centre entry becomes nonzero, giving
$lAh$.
\item For $X=1,Y=0$ the left block absorbs the matrix with
first column $(S,c)^t$. A nonzero pivot on its left leaves
one value of $S$ making the new pivot zero. A zero pivot
leaves none since the row is nonzero and $c$ is a unit.
For a full left endpoint the column varies as $S u+c u'$.
Its two coordinates have different roots. For a singleton
one coordinate is a nonzero constant and the other has one
root, with the resulting singleton supported on the opposite
index. These are precisely the coefficients of $T(l)$.
\item For $X=0,Y=1$ the same calculation on rows gives $T(h)$.
\item For $X=1,Y\ne0$ and at least one other cut, the new
test has the form $L_1SR_1+L_1bY R_2+L_2cR_1$ of the
preceding proof. If the selected entry on one interior side
is nonzero, for each $Y$ the test on the opposite side is
the preceding one-parameter update with $S$ translated and
scaled by units. This gives $(Q-1)T$ there. If that selected
entry is zero, the opposite test is unchanged up to a unit
and both $Y\ne0$ and $S$ are free. This gives $Q(Q-1)$.
For two exterior letters, \eqref{last10} gives an invertible
diagonal matrix. Its diagonal entries range up to common
scalar and satisfy
$u_2v_2 h_1+u_1v_1 h_2=0$ with $h_1h_2\ne0$.
Conversely every such diagonal matrix gives a unique projective
direction because the other three entries in the middle frame
are invertible linear coordinates in $[X:S:Y]$, and the
determinant forces $XY\ne0$. This is exactly the matrix $H$.
\end{enumerate}
The choices in these four cases are affine spaces, nonempty
opens in affine spaces or products of such choices, with
the indicated sizes. In families one may trivialize the
normal coordinates on a finite stratification. Deleting one
or two distinct sections of an affine line has the stated
class by subtraction, even when the sections vary. At any
subsequent step the same argument applies on each resulting
stratum. Once all $V$'s disappear the final condition at
the remaining cuts is exactly $P$. This proves the class
and count assertions for a geometric order of the reductions.
Each nonempty branch has dimension given by the sum of its
step dimensions and contributes a monic polynomial of this
degree. Since leading coefficients cannot cancel among the
branches of maximal dimension, the dimension claim follows.

We now check independence even for a formal choice of $V$.
On interior letters take $A=1$ in the commutative algebra
with $V^2+(Q-1)V=Q$. Multiplication by $h_0=V+(Q-1)$ is
$T$. The two endpoint spaces are modules over this algebra
since $R^2=(Q-1)R+QI$. The join with at least one interior
letter is multiplication by the product and by $(Q-1)h_0$.
The scalar pairing on endpoints is balanced because
$RH=HR^{\mathsf t}$. Thus, whenever defined,
\[
 B(Tl,h)=B(l,Th),\quad T B(l,h)=B(Tl,h),\quad
 B(B(l,h),j)=B(l,B(h,j)).
\]
For the last formula with exterior letters at both ends the
middle letter is interior and the assertion follows from
balance.

Two disjoint triples commute. For triples overlapping in
the middle letter of $l V h V j$, applying either reduction
first and then the other gives equal sums by the displayed
identities, since every operation on the common letter is an
identity, $T$, or a join. For $l V V h$, reduce the first
$V$ and then the original second $V$ wherever it remains.
The result is
\[
\begin{aligned}
 &l A A h+l T(A)h+l A T(h)+(Q-1)l T(h)\\
 &\quad +T(l)A h+T^2(l)h+T(l)T(h)+B(T(l),h)\\
 &\quad +Q l A h+Q(Q-1)l h.
\end{aligned}
\]
The reverse order is its reflection, exchanging left and
right. The terms agree after using
$T^2=(Q-1)T+Q$ and $B(Tl,h)=B(l,Th)$.
Induction on length and then the number of vanishing
letters proves the asserted independence.
\end{proof}

\subsection{A sharp threshold for semismallness}
We use the strict smallness condition of intersection cohomology
for the fibre comparisons below. It requires the locus of fibres of
dimension at least $a$ to have codimension strictly greater
than $2a$ for every positive $a$. Semismallness allows equality.

\begin{theorem}\label{small10}
For any order of Theorem~\ref{global10} the resolution is
small in this strict sense exactly for $d\le6$, and semismall
exactly for $d\le9$. More precisely, on a nonempty boundary
stratum of codimension $c$ in $C$ the fibre dimension is at most
\[
                      \left\lfloor 2(c-1)/3\right\rfloor .
\]
For each $n\ge1$ equality holds at codimension $3n-2$
whenever $d\ge3n+1$.
\end{theorem}
\begin{proof}
Write $k$ for the number of $V$'s and $h$ for the number of
singleton ends. By the independent conditions in the original
ambient space the codimension in $C$ is $c=r+k+h-2$. Use the
same combinatorial function on intermediate words. A successful
terminal word with cuts has $k=0,h=2$, hence $c=r\ge1$.
For a scalar termination through $B$ the full-full case has
$c=1$ and fibre dimension zero, while opposite singletons
have $c=3$ and dimension one.

For each nonterminal transition put $b$ equal to the degree
of its coefficient and $c'$ equal to the new value.
In $l A h$ the degree is zero and $c-c'=1$. A one-sided
update removes one cut and the central zero. It creates at
most one new vanishing test, which then fixes $S$.
Thus $c-c'\ge1$ for $b=0$ and $c-c'\ge2$ for $b=1$.
In a join two cuts and the central zero disappear. If the
new test increases the number of vanishing tests compared
with the two old neighbours, $S$ is fixed for each nonzero
$Y$ and $b=1$. Otherwise $b\le2$. Hence $c-c'\ge2$ in the
former case and $c-c'\ge3$ in the latter. In all cases
$3b\le2(c-c')$. Induct from the terminal cases to get the
bound on $\deg\Phi$.

For sharpness take $2n$ cuts with full ends and interior word
$V A V A\cdots A V$ with $n$ vanishing entries. Use blocks
of size two at those zeros and size one elsewhere. Extra rows
can be put in the first end block, which is full on a
nonempty open. These choices exist geometrically by the
block calculation. The codimension is $3n-2$. Reduce the
leftmost $V$ by joining the full endpoint to the following
$A$, retaining a full endpoint. The coefficient is
$(Q-1)(Q-2)$. Repeat $n-1$ times and terminate between full
ends. This branch has dimension $2(n-1)$, giving equality.
The argument concerns geometric dimension even at a field
size where some choice has no rational points.

The bound is strictly below $c/2$ for $c\le3$ and at most
$c/2$ for $c\le6$. Since $\dim C=d-3$, this gives the two
positive assertions. The sharp examples with $n=2,3$ give
respectively dimension two at codimension four and dimension
four at codimension seven, proving the failures.
\end{proof}

\subsection{Which conclusions are intrinsic to the singular model?}
The dimension statement below is the elementary discrepancy
comparison on smooth spaces. The point-count argument localizes
the integration method of V.~V.~Batyrev,
\href{https://arxiv.org/abs/alg-geom/9710020}{\emph{Birational
Calabi--Yau $n$-folds have equal Betti numbers}}, to a single
residue class on the base. We give both arguments to include
positive characteristic and to distinguish dimensions and
counts from a possible isomorphism of fibres.

\begin{corollary}\label{allcrepant10}
Let $f:Y\to C$ be any proper crepant resolution by a smooth
variety. At every geometric point its fibre has the same
dimension as the corresponding fibre of $C^+$. In particular
no such resolution is small in the strict sense for $d\ge7$,
or semismall for $d\ge10$. Over a finite field the two
fibres over each rational point have equal point counts,
also after any finite field extension.
\end{corollary}
\begin{proof}
Write $Y_1=C^+$ and $Y_2=Y$. The complete intersection $C$
has trivial dualizing sheaf by adjunction. Fix a generating
form $\omega$ on the smooth open of $C$ from this
trivialization. Its pullbacks to both resolutions are
nowhere vanishing top forms by crepancy.

For dimensions we may extend the ground field to the
algebraically closed field of a geometric point $p$, so that
$p$ is closed after base change. Take an irreducible component
$Z_1$ of maximal dimension in the reduced fibre on $Y_1$.
Put $a=\operatorname{codim}_{Y_1}Z_1\ge1$. Near its generic
point it is smooth. On this open blow up $Z_1$, and let $E$
be its exceptional prime divisor, using $Z_1$ itself if $a=1$.
In coordinates $t_1,\ldots,t_a$ cutting out $Z_1$, one chart
is $t_1=s$, $t_i=su_i$ for $2\le i\le a$. The factor in
the top differential is $s^{a-1}$, so
$\operatorname{ord}_E\omega=a-1$.

The rational map from this chart to $Y_2$ is defined at
the generic point of $E$ by the valuative criterion over
$C$. It extends to a neighbourhood of that generic point
by taking finitely many affine coordinate functions regular
in the valuation ring. The closure $Z_2$ of the image of
the generic point lies in the fibre over $p$. At its generic
point choose smooth local equations $v_1,\ldots,v_b$,
where $b=\operatorname{codim}_{Y_2}Z_2$, and complete
their differentials to a local basis. Each $v_i$ pulls
back to $s w_i$ with $w_i$ regular near the generic point
of $E$. In the wedge of the $b$ differentials
$w_i\,ds+s\,dw_i$, at most one $ds$ survives. Thus
$\operatorname{ord}_E\omega\ge b-1$. We obtain $b\le a$,
so the second fibre has dimension at least that of the
first. Interchanging the two resolutions gives equality.

For counts let $k$ be any finite field of definition of the
data and the chosen rational point $p$. Put $Q=\#k$,
$\mathcal O=k[[s]]$, $L=k((s))$, with $|s|=Q^{-1}$.
Normalize additive measure on $\mathcal O^m$ to one.
On either $Y_i(L)$ use the measure of $|\omega|$. In
local analytic coordinates this is additive measure
multiplied by the absolute value of the coefficient of
the differential form. To see coordinate independence,
on sufficiently small balls about a point the coordinate
change, after translation and removal of its invertible
linear term, is the identity plus a strict contraction.
Indeed the rescaled higher terms have coefficients in
$s\mathcal O$ on a unit ball. The contraction principle
then gives a bijection preserving all congruence classes
as a partition into balls of the same radii. The
linear term contributes its absolute determinant, also
the absolute Jacobian throughout such a ball.

By properness all these points have a reduction.
For any $y\in Y_i(k)$, smooth coordinates at $y$ identify
its residue class with $(s\mathcal O)^m$ by successive
lifting in an \'etale chart. The coefficient of $\omega$
is a unit there. Thus the set reducing above $p$ has measure
\[
                 Q^{-m}\#(Y_i)_p(k).
\]
A proper closed subset of $Y_i$ has measure zero. In an
\'etale chart its image is contained in a closed set of
dimension less than $m$, so it suffices to consider the
zero set of a nonzero polynomial in $m$ coordinates. This
has measure zero by induction on $m$ and Fubini's theorem,
separating the locus where all coefficients in the last
variable vanish. We may therefore restrict to the common
dense open of $C$ over which both maps are isomorphisms.
There the forms coincide, and the two reductions in $C$
of each common $L$-point agree by separatedness. The
two sets reducing above $p$ have equal measure, proving
the claim.
\end{proof}

\subsection{The cohomological correction in closed form}
We give the generating function in length. This avoids both
a choice of blowup order and a list of local analytic types.
Set
\[
 g=1+(1+Q)x,\qquad
 \Delta=(1-(1+Q)x)^2-16Qx^2,\qquad S_0=\sqrt{1-4Qx^2}.
\]
All square roots in this subsection have constant coefficient
one. Define $J^+_d$ by
\begin{equation}\label{Jplus10}
 \sum_{d\ge3}J^+_d(Q)x^d
 =\frac{x}{2Qg}
       \left(\frac{2}{g+\sqrt{\Delta}}-\frac{1}{S_0}\right).
\end{equation}
The initial $J^+_3=1$ is a formal convention. For $d\ge4$
these are integral polynomials of degree $m=d-3$. The first
values after Theorem~\ref{sevenfour}, in increasing powers of
$Q$, are
\[
\begin{array}{c|l}
d&\text{coefficients of }J^+_d\\ \hline
8&(1,72,733,733,72,1)\\
9&(1,99,1657,4875,1657,99,1)\\
10&(1,130,3206,17970,17970,3206,130,1).
\end{array}
\]

\begin{theorem}\label{allweights10}
Under the hypotheses of \eqref{resfull}, write
$J_d^+(Q)=\sum_{i=0}^m j_i^+ Q^i$. Then
\[
 \#C^+(\F_Q)=J^+_d(Q)+(-1)^m\tr(F^a\mid V_{\rm sm}(1)),
                   \qquad Q=q^a.
\]
The same count holds on any proper smooth crepant resolution
by Corollary~\ref{allcrepant10}. For rational $\ell$-adic cohomology with $\ell$ prime to $q$
the characteristic polynomial $\det(1-tF)$ in degree $b$
is the product of the following factors, with an empty
product equal to one.
\begin{itemize}
\item Include $(1-q^i t)^{j_i^+}$ if $b=2i$.
\item Include $P_-(t)$ if $b=m$.
\end{itemize}
In particular for odd $m$ the entire middle polynomial is
$P_-$, and for even $m$ all odd cohomology vanishes.
For arbitrary matrices as in Theorem~\ref{global10}, the
universal boundary contribution is still the polynomial
$E_d^+$ computed below.
\end{theorem}
\begin{proof}
Let $E_d^+$ be the sum of the weights in Proposition~\ref{ranks9}
multiplied by $\Phi$ on every word, now retaining smooth
strata as well. The recurrence for a specified zero entry
uses just invertibility and nonvanishing of the entries of
the original matrices. It holds also in the Grothendieck
ring, because the new zero is a graph on the open where
the two previous entries are nonzero. Hence
\[
 [C^+]=[C^\circ]+E_d^+([\mathbb A^1])
\]
in that ring, and analogously for point counts. Each nonempty
stratum has dimension $m-c$ and its initial weight has that
degree, since a specified vanishing entry costs one parameter.
The bound of Theorem~\ref{small10} gives $\deg E_d^+<m$.
By \eqref{resfull} the desired coefficient polynomial is
\begin{equation}\label{jadd10}
 J_d^+=J_d-E_d+E_d^+=E_d^+-\frac{u_{d-1}+B_d}{2Q}.
\end{equation}
This proves integrality, and the leading coefficient is one,
either by the earlier recurrences or the computation below.

\paragraph{Summing boundary words.}
Write $D=(1+2x)(1-(Q-1)x)$. The block series for all blocks
and for a specified zero are, respectively,
\[
 \sum_{i\ge1}A_ix^i=\frac{x}{1-(Q-1)x},\qquad
 \sum_{i\ge1}z_ix^i=\frac{x^2}{D}.
\]
The second follows by $z_{i+1}=A_i-2z_i$. Thus the exterior
weights are the column $\lambda=x(1,x,x)^{\mathsf t}/D$.
Include a factor two at each interior block for a cut value.
The interior weights for $A,V$ are
\[
              u=\frac{2x(1+x)}D,\qquad v=\frac{2x^2}D.
\]
One further factor two accounts for the first cut.
Let $G_k$ be the three-by-three matrix whose $(i,j)$ entry
sums $\Phi(e_i A^k w e_j)$ over all interior words $w$ with
weight $u^{\#A(w)}v^{\#V(w)}$, including the empty word.
Then
\[
                    \sum_{d\ge2} E_d^+ x^d
                     =2\lambda^{\mathsf t}G_0\lambda .
\]
These are well-defined formal series since $u,v$ have
positive order. Define $F_k$ by inserting one $V$ after
$A^k$ in this sum. Define $D_k$ by applying $T$ to the
first letter of $w e_j$ instead. Splitting at that letter
gives
\begin{align*}
 G_k&=P+uG_{k+1}+v F_k,\\
 D_k&=P R^{\mathsf t}+u\big((Q-1)G_{k+1}+F_k\big)+QvG_{k+1}\\
    &=P R^{\mathsf t}-t_0 P+t_0 G_k-2G_{k+1},\qquad t_0=u/v .
\end{align*}
The last equality uses $(Q-1)u+Qv-u^2/v=-2$.
For $k\ge1$, reducing the displayed $V$ in $F_k$ by
\eqref{rewrite10} gives
\[
 F_k-F_{k-1}=G_{k+1}+(Q-1)G_k+D_k+(Q-1)D_{k-1}.
\]
Here $F_{k-1}$ comes from the $V$ term of $T(A)$.
At $k=0$ the endpoint on the left gives instead
\[
 F_0=G_1+R G_0+D_0+H+(Q-1)(uR+Qv I)G_0 .
\]
Indeed the join term gives $H$ at the empty word and
$(Q-1)T(e_i)$ or $Q(Q-1)e_i$ at the two possible first
interior letters.

\paragraph{Solving the recurrence.}
Substitution gives, for $k\ge1$,
\[
 (v-u)G_{k+1}+(1+(Q-1)v)G_k-(1+(Q-1)u)G_{k-1}
                   =vQ(P R^{\mathsf t}-t_0 P).
\]
The constant particular solution is
$G_*=P+x(P-P R^{\mathsf t})$. Multiplying the homogeneous
recurrence by $-D$ yields the characteristic equation
\[
             2x z^2-(1+(3-Q)x)z+g=0 .
\]
One root $\zeta=(1+(3-Q)x-\sqrt{\Delta})/(4x)$ is regular
at zero. The other has a simple pole. Over the Laurent
series field the general solution is the sum of the
particular solution and the two geometric progressions.
Since all $G_k$ are regular at zero the coefficient of the
pole root must be zero. Thus $G_1=(1-\zeta)G_*+\zeta G_0$.
Using the equation for $F_0$ now gives
\[
 \begin{aligned}
 (\alpha I-\beta R)G_0
    &=(1-u)P+v(P R^{\mathsf t}+H)+(u-v)(1-\zeta)G_*,\\
 \alpha&=1-u-Q(Q-1)v^2+(v-u)\zeta,\qquad
 \beta=v(1+(Q-1)u).
 \end{aligned}
\]
The matrix has identity constant term. To make explicit
the final scalar elimination, call the right side $N$.
The relation on $R^2$ gives
\[
 2\lambda^{\mathsf t}G_0\lambda
   =\frac{2\lambda^{\mathsf t}
       ((\alpha-(Q-1)\beta)I+\beta R)N\lambda}
          {(\alpha-Q\beta)(\alpha+\beta)} .
\]
Substitute $\lambda=x(1,x,x)^{\mathsf t}/D$ and reduce
$2x\zeta^2=(1+(3-Q)x)\zeta-g$. The result is
\begin{equation}\label{ebound10}
 2\lambda^{\mathsf t}G_0\lambda
     =\frac{x}{Q(1+Q+4Qx)}
       \left(\frac{\zeta}{g}
               -\frac{1+2x+4Qx^2}{D}\right).
\end{equation}
For a scalar verification of this matrix step one can use
$w=(1,x,x)^{\mathsf t}$ and the four columns
\[
 \begin{aligned}
 Pw&=(0,x,x)^{\mathsf t},&
 P R^{\mathsf t}w&=(0,1+x,1+x)^{\mathsf t},\\
 Hw&=(1,(Q-1)x,(Q-1)x)^{\mathsf t},&
 R^{\mathsf t}w&=(Q-2+2(Q-1)x,1+x,1+x)^{\mathsf t}.
 \end{aligned}
\]
The script \texttt{fibres10.py} checks \eqref{ebound10}
by polynomial reduction after clearing denominators.

\paragraph{The two trace corrections.}
From \eqref{exactH} use $R_j=4z_j$, $v_{j+1}=Qu_j$ and
the earlier recurrence for $u_j$. Summing with $U=\sum_{j\ge1}u_jx^j$
gives
\[
 (1+x-2Qx^2)U
     =-\frac{2x}{1+2x}-\frac{2Qx^2(1-2x)}{D},
       \qquad U=-\frac{2x}D .
\]
For the polynomial $B_d$, summing the geometric series in
its definition gives
\[
 B_d=\frac{(-1)^d}{1-Q}
       \sum_{i=0}^d\binom di (1-Q^{\min(i,d-i)}).
\]
To sum the second term, let
$L_k=\sum_{j\ge0}\binom{2j+k}{j}Q^j x^{2j+k}$ for $k\ge0$.
Then $L_0=1/S_0$ by the binomial series. Pascal's formula
gives $L_k=xL_{k-1}+QxL_{k+1}$ for $k\ge1$.
As before the root with a pole cannot contribute, so
$L_k=\mu^k/S_0$, $\mu=2x/(1+S_0)$.
Grouping by $k=|2i-d|$ yields
\[
 \sum_{d\ge0}(-x)^d\sum_i\binom di Q^{\min(i,d-i)}
   =\frac{1-\mu}{S_0(1+\mu)}
   =\frac1g+\frac{(Q-1)x}{gS_0}.
\]
Consequently $\sum_{d\ge2}B_d x^d=
(x/g)(1/S_0-1/(1+2x))$. Substituting this, $xU$ and
\eqref{ebound10} into \eqref{jadd10} gives
\[
 \frac{x}{2Qg}
  \left(\frac{2\zeta+Q-1}{1+Q+4Qx}-\frac1{S_0}\right).
\]
Since $g^2-\Delta=4x(1+Q+4Qx)$ this is
\eqref{Jplus10}. The coefficient of $x^2$ vanishes.

\paragraph{Separating the cohomological degrees.}
For each extension the trace formula follows by adding the
boundary contribution to \eqref{rescounts} and \eqref{resfull}.
Exponentiating all these equalities gives
\[
 Z(C^+,t)=P_-(t)^{(-1)^{m+1}}
                  \prod_i(1-q^it)^{-j_i^+}.
\]
Smoothness and projectivity give purity in each degree
\cite{Weil}. The roots contributed by $P_-$ have weight
$m$ in the reciprocal-root convention. Therefore the factors
separate by the indicated degrees. The coefficient assertions,
including the absence of negative multiplicities, follow
also from the next calculation.
\end{proof}

\begin{corollary}\label{gamma10}
The universal polynomial has a positive integral expansion
\[
 J^+_d(Q)=\sum_{j=0}^{\lfloor(d-3)/2\rfloor}
          \gamma_{d,j} Q^j(1+Q)^{d-3-2j},\qquad
 \gamma_{d,0}=1 .
\]
In particular it is palindromic and unimodal, and
$j_1^+=d(2d-7)$ for $d\ge5$. In even middle degree this
counts the indicated factors in addition to $P_-$.
\end{corollary}
\begin{proof}
Put $y=(1+Q)x$, $z=Qx^2$. Define
\[
 F(y,z)=\frac{2}{1+y+\sqrt{(1-y)^2-16z}},\qquad
 \mathcal C(t)=\frac{1-\sqrt{1-4t}}{2t}.
\]
The coefficients of $\mathcal C$ are positive integers by
$\mathcal C=1+t\mathcal C^2$. Direct substitution gives
\[
 F(y,z)=\left(1-\frac{4z}{1-y}
                    \mathcal C(4z/(1-y)^2)\right)^{-1}.
\]
For $n\ge1$ let $F_n(y)=[z^n]F(y,z)$ and
\[
 K_n(y)=\frac{F_n(y)-\binom{2n}{n}}{2(1+y)}.
\]
Expanding the geometric series gives
\[
 F_n(y)=4^n\sum_{k=1}^n
    [t^{n-k}]\mathcal C(t)^k\,(1-y)^{-(2n-k)}.
\]
All its coefficients are even, positive and nondecreasing
in the power of $y$. Its constant coefficient is at least
$4^n>\binom{2n}{n}$. Thus $K_n$ has positive integral
coefficients. Indeed after subtracting the positive even
central binomial coefficient the first two coefficients
strictly increase, and the remaining sequence is nondecreasing.
Division by $1+y$ takes alternating partial sums, positive
by grouping adjacent differences.

Formula \eqref{Jplus10} is $\sum_{n\ge1}x^{2n+1}Q^{n-1}
K_n((1+Q)x)$. Hence
$\gamma_{d,j}=[y^{d-3-2j}]K_{j+1}(y)$.
The two initial series are
\[
 K_1(y)=\frac1{1-y},\qquad
 K_2(y)=\frac{13-12y+3y^2}{(1-y)^3}.
\]
The coefficient of $Q$ for $d\ge5$ is therefore
$d-3+2(d-5)^2+12(d-5)+13=d(2d-7)$.
Each shifted binomial row is symmetric and unimodal with
the same centre, proving the last shape assertions.
\end{proof}

\paragraph{Scope of the calculation.}
The fibre recursion uses only the successive projective
directions and the two endpoint supports. It proves equality
of the fibre classes for the allowed orders, without asserting
that the resolutions themselves are isomorphic. The Frobenius
calculation concerns the stated residual model and requires
the trace comparison hypotheses of \eqref{resfull}. It does
not identify cycles generating the full weight-$m$ summand.
Corollary~\ref{allcrepant10} rules out changing the
semismallness threshold by choosing different proper crepant
models. It remains open here whether the positive binomial
expansion of $J^+_d$ can be realized by an explicit geometric
decomposition, for instance by constructing algebraic
projectors onto the predicted Tate summands.

\section{Returning to the real series}
Let $-1<u_i<1$ and define
\[
 I_{ij}=[u_i u_j-\rho_{ij},u_i u_j+\rho_{ij}],
 \quad \rho_{ij}=\sqrt{(1-u_i^2)(1-u_j^2)},\qquad
 f_{ij}(x)=\frac{\mathbf1_{I_{ij}^{\circ}}(x)}
 {\pi\sqrt{\rho_{ij}^2-(x-u_i u_j)^2}}
\]
on the interval interiors and zero elsewhere. For four distinct
endpoints lying in $(-1,1)$ the Abel value satisfies
\[
 \lim_{t\uparrow1}\sum_{k\ge0}(2k+1)t^k\prod_iP_k(u_i)
       =2\int_{-1}^1 f_{12}(x)f_{34}(x)\,\mathrm dx .
\]
This is the elliptic-integral phenomenon of \cite{Bar}. We give
the argument to specify the normalization. By averaging the Legendre
addition formula \cite{DLMF} on the azimuth,
$\int P_k(x)f_{ij}(x)\,\mathrm dx=P_k(u_i)P_k(u_j)$.
The kernel $\frac12\sum_k(2k+1)t^kP_k(x)P_k(y)$ is a positive
approximate identity of mass one. Indeed it is the azimuthal
average of $(1-t^2)/(2(1-2tz+t^2)^{3/2})$ with
$z=xy+\sqrt{(1-x^2)(1-y^2)}\cos\phi$, by the generating function.
Mass follows by orthogonality and it tends uniformly to zero away
from $x=y$. Split each density by continuous cutoffs into a
continuous function and an integrable remainder supported near
its two endpoints. The two remainders have separated supports.
This proves the limit by uniform convergence on continuous
functions and the off-diagonal estimate.

Choosing $h_i=u_i+\mathrm i\sqrt{1-u_i^2}$ shows that doubling the
four endpoints gives exactly the roots of the quartic above.
If the intervals overlap in positive length, the last integral
is a period up to its explicit scale. If they are disjoint the
selected real period vanishes. This does not annihilate the
rank-two variation. Write $G=t^{1/2}\sum_k t^k\prod_iP_k(u_i)$. The left
side is $2\lim_{t\uparrow1}t\,\mathrm dG/\mathrm dt$.
There is no division by $G$. In particular an arithmetic evaluation
of the derivative does not evaluate the rank-ten period itself.

\paragraph{A Gauss equation on the smaller summand.}
On a positive-overlap chamber let $\Gamma$ traverse the overlap
in the $v=2x$ coordinate on the positive sheet of the quartic and
return on the other sheet. Denote the cubic coordinates in
\eqref{lambda} by $x',y'$. The Abel identity gives
\[
 (\theta G)_{t=1}=\frac1{\pi^2}\oint_\Gamma\frac{\mathrm dv}{k}
                =\frac1{\pi^2}\oint_\Gamma\frac{\mathrm dx'}{y'} .
\]
Indeed $k(2x)=4\sqrt{\prod_j(x-e_j/2)}$ on the common interval
and $\mathrm dx'/y'=\mathrm dv/k$ by the displayed substitution.
All normalized slopes have modulus one and the endpoint exclusion
ensures regularity at $t=1$. The path $0<t<1$ has no transversal
collision. Thus this identity continues from a real open chamber to
an equality of complex period germs. After multiplying by
$\sqrt{-D}$ locally, the right side factors through $\lambda$ as
a multivalued function $g$ satisfying
\[
 \lambda(1-\lambda)g''+(1-2\lambda)g'-\tfrac14g=0.
\]
For $f=(x(x-1)(x-\lambda))^{-1/2}$ the displayed operator sends
$f\,\mathrm dx$ to $\mathrm d_x(x(x-1)f/(2(x-\lambda)))$,
as direct differentiation verifies. This proves the equation by
integration on locally transported closed cycles. By the orbit
argument of Proposition~\ref{two} the nonzero period generates
the entire smaller system. This gives a complex check of the
quartic while the finite-field calculation fixes its arithmetic twist.

\section{Code and reproducibility}
The complete R10 archive, including the manuscript sources, code, input data and reference outputs, is deposited at \href{https://doi.org/10.5281/zenodo.25706167}{DOI 10.5281/zenodo.25706167}. The material for this study is in \path{Code/X/}. The principal entry points are \path{Code/X/universal_gpu10.py}, \path{Code/X/ambient10.py}, \path{Code/X/fibres10.py}, \path{Code/X/residual9.py}. The archive README and \path{Code/check_R10.sh} describe the cross-paper checks. Finite computational checks do not by themselves prove the geometric or motivic assertions.

The script \texttt{reciprocal.py} enumerates norm fibres in a
quadratic extension, determines the last coordinate by the product
condition and tests the product in the base field. It checks both
powers at seven. The script \texttt{elliptic.py} computes the split
and norm-one convolutions using the trace recurrence
$\tau(x^{j+1})=\tau(x)\tau(x^j)-\tau(x^{j-1})$.
For each admissible unordered multiset of four inverse pairs at
the ten listed primes it compares all three pairings.
The program \texttt{elliptic\_general\_test.py} checks arbitrary
square classes and the cubic twist. The independent direct enumeration in \texttt{ordered.py} verifies all
8496 admissible ordered inputs modulo row scalings over the primes
through thirteen. The checks use Python 3.12, NumPy 2.3.5 and
python-flint 0.9.0. The additional calculation in Section~\ref{alllocal} uses Python 3 and python-flint 0.9.0. These checks do not verify the arguments with
families or settle priority.

The independent script \texttt{full\_recovery.py} tests the residual
count, two-torus identity, extra tree states and lifted coefficient
formulas. It also verifies the two five-row tuples at seven.
The additional calculation \texttt{two\_polynomials.py} uses
python-flint for four extension traces of each tuple. See
\texttt{nodes.py} for the boundary singularity check.

\paragraph{Checks for the simultaneous resolution.}
The supplementary directory \texttt{X} includes
\texttt{universal\_gpu10.py} and its device log. Seven ambient
runs enumerate $1\,308\,507\,136$ tuples for
\[
 (d,p)=(8,11),(9,11),(10,7),(11,5),(12,5),(13,3),(15,3).
\]
Each tuple supplies its cut count and, at a common zero,
its Jacobian rank. The independent \texttt{ambient10.py}
computes the same tables from boundary strata. Nine local runs
enumerate $850\,871\,376$ choices of normalized end frames
and exceptional coordinates in the last chart of
\eqref{last10}, for primes from $3$ to $29$. They record
the endpoint supports and the rank in the two direction
variables. The recovery by varying the ends is proved
by differentiation in Section~\ref{ambient10}. For full ends there are $p^2(p-1)^2$
solutions. For each opposite pair there are $p^2(p-1)$.
In this last case the second differential comes from the
centre. The separate \texttt{fibres10.py} compares two
reduction orders with the generating series through ten
rows. These finite tests check the formulas independently
of the geometric induction.

\paragraph{Questions.}
Can cycles realize the positive expansion of
Corollary~\ref{gamma10}? Can one give a Chow correspondence
for the elliptic realization and compare the crepant models
by explicit correspondences? A singular torus intersection
would require additional centres away from the boundary.

\section*{Preparation}
This research manuscript and the computational checks were prepared
with OpenAI assistance for independent review by the authors.


\begin{thebibliography}{99}
\bibitem{AB} M. F. Atiyah and R. Bott,
\emph{A Lefschetz fixed point formula for elliptic complexes. II.
Applications}, Ann. of Math. (2) 88 (1968), 451--491.
\bibitem{Bar} A. S. Baranov,
\emph{On series containing products of Legendre polynomials},
Math. Notes 80 (2006), 167--174.
\href{https://doi.org/10.4213/mzm2796}{Russian original}.
\bibitem{Weil} P. Deligne, \emph{La conjecture de Weil. I},
Publ. Math. IH\'ES 43 (1974), 273--307.
\bibitem{Del} P. Deligne, \emph{Th\'eorie de Hodge II}, Publ. Math.
IH\'ES 40 (1971), 5--57.
\bibitem{DLMF} NIST, \emph{Digital Library of Mathematical Functions},
\href{https://dlmf.nist.gov/14.18}{\S14.18}.
\bibitem{Tower} V.~Men\dj{}u\v{s}i\'c and S.~Pineda Montoya,
\emph{Trinomial K3 covers, quadratic descent and the geometric
two-isogeny of six lines}, companion manuscript (2026).
\bibitem{Cyc} V.~Men\dj{}u\v{s}i\'c and S.~Pineda Montoya,
\emph{Cyclic hyperplane periods, their Hodge numbers and the differential
rank of products of trinomial coefficients}, companion manuscript (2026).
\bibitem{Count} V.~Men\dj{}u\v{s}i\'c and S.~Pineda Montoya,
\emph{Boundary terms and Frobenius traces for cyclic hyperplane
arrangements}, companion manuscript (2026).
\bibitem{Ser} J.-P. Serre, \emph{Lectures on $N_X(p)$},
Chapman \& Hall/CRC Research Notes in Mathematics 11 (2012), \S9.3.
\bibitem{Blockslopes} V.~Men\dj{}u\v{s}i\'c and S.~Pineda Montoya,
\emph{Prime-power blocks of Legendre products and the elliptic trace of a
reciprocal double octic}, companion manuscript (2026).
\bibitem{Tree} V.~Men\dj{}u\v{s}i\'c and S.~Pineda Montoya,
\emph{A ruled correspondence for reciprocal periods and a reduction by two dimensions}, companion manuscript (2026).
\end{thebibliography}
\end{document}